%% file: main.tex
\documentclass[runningheads,envcountsame,orivec]{llncs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,microtype,enumitem}
\usepackage{xurl,float}
\usepackage[hidelinks]{hyperref}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\C}{\mathcal C}

\newcommand{\ct}{\operatorname{ct}}

\newcommand{\Com}{\mathsf{Com}}
\newcommand{\Enc}{\mathsf E}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\pack}{\operatorname{pack}}
\newcommand{\eq}{\operatorname{eq}}

\newcommand{\MLWE}{\mathsf{MLWE}}

\title{How Much State Does Lattice Folding Need?}
\author{
Tianpei Lu$^{1}$ \quad Shenghao Yuan$^{1}$  \quad Kui Ren$^{1}$\\[6pt]
\normalsize $^{1}$The State Key Laboratory of Blockchain and Data Security, Zhejiang University. \\[4pt]
\small \texttt{\{lutianpei, kuiren\}@zju.edu.cn}, \quad \texttt{shenghaoyuan0928@163.com}
}\institute{}
\authorrunning{Tianpei Lu, Shenghao Yuan, and Kui Ren}
\hypersetup{pdftitle={How Much State Does Lattice Folding Need?},pdfauthor={Tianpei Lu, Shenghao Yuan, Kui Ren}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
In a lattice folding scheme, the prover may have to bind a partial
evaluation of each witness before the verifier samples the ring
challenges. Akita uses a challenge subring to keep these partials
small. We ask whether a different sampler or encoding could use
fewer field elements.
We prove a converse for direct coefficient packing and exact linear
updates. In power-of-two cyclotomic rings, under an explicit norm
condition, we determine the largest challenge set that fits in
width $k$ while escaping the canonical dimension-$k$ subring.
The only maximizers are two Lee balls fixed by signed inversions.
We also give a sharp bound for scalar queries after two
multiplications when $q\equiv5\pmod 8$ and the challenge span
contains $1$. For $q=2^{64}-59$, degree $512$, width $128$ and norm budget $56$,
the two bounds allow $126.62$ and $148.28$ bits of noncanonical
support, respectively.
For two Akita root schedules, we prove optimal widths of $64$ and
$128$ extension-field elements per block and claim. In the latter
schedule, $127$ suffice for every single-challenge scalar query,
yet updating the partial even once requires all $128$.
\keywords{Lattice-based folding \and Polynomial commitments \and Short challenges \and Cyclotomic rings}
\end{abstract}

\section{Introduction}
Folding reduces several claims about committed witnesses $z_i$ to one
claim about $z'=\sum_i c_i z_i$, where the verifier samples the
challenges $c_i$ after the commitments are fixed~\cite{nova,lf}. Over a field, a
linear evaluation claim needs no further input from the prover.
Given the values $\ell(z_i)$,
the verifier computes $\ell(z')=\sum_i c_i\ell(z_i)$.

This calculation changes when a lattice commitment packs the witness
into the coefficients of a polynomial. A ring challenge acts by
negacyclic convolution. Even the challenge $X$ moves the last
coefficient to the first position and changes its sign. A commitment to the first coefficient alone leaves the
verifier unable to update that claim.

Akita~\cite[Sec.~5.3]{akitapaper} addresses this problem by binding a
\emph{partial evaluation} for each block. It evaluates some variables
of a multilinear polynomial and retains the remaining coordinates as a
polynomial over the evaluation field. Challenges come from a subring
that acts on both representations. Once the prover has bound the
partials, the verifier can specify their folded value using the same
challenges that fold the witness.

\paragraph{Can one discard a coordinate?}
Consider the width-$128$ root schedule analyzed in
Section~\ref{sec:akita}. Its challenge decoder never uses the last
monomial $U^{127}$. At a suitable opening point there are consequently
only $127$ independent scalar queries, even though the protocol binds
$128$ field elements. To save one element per block, we would have to retain enough information to form the folded partial.
Two allowed challenges can put a nonzero coefficient on $U^{127}$ in
their product. The discarded information then affects the next scalar
answer. Could a different choice of challenges, or a change of basis
in the partial, make the saving possible?

The challenge set also has to meet the needs of extraction. A short challenge controls the
growth of a folded opening, since
$\|cz\|_\infty\le\|c\|_1\|z\|_\infty$ on integer lifts.
A large challenge set limits the probability of guessing a uniform
challenge. In extraction, two different challenges should also have
invertible difference so that their responses can be normalized~\cite{ls,acx}.
We ask the following question with these constraints in mind.
\begin{quote}\itshape
For a given norm budget and number of challenge choices, how many
field elements must a prover bind to support an exact linear update?
When does attaining that width force the choice of subring?
\end{quote}

\subsection{Our results}
We fix the coefficient packing and the scalar claim. The designer may
choose any set $\C$ of ring multipliers and any linear encoding of a
block. For a fixed opening point, the encoding $Hz$ must recover the
claim and admit a public update
\[
                 H(cz)=B_c Hz \qquad(c\in\C).
\]
The width is the number of extension-field elements in $Hz$. We count
the values being authenticated, whether revealed or hidden under a
commitment. The update receives no further witness-dependent data.
It suffices to impose this identity for one fold, even if the next fold
uses a fresh opening point.

Write $R_q=\F_q[X]/(X^d+1)$ and $S_k=\F_q[X^{d/k}]$.
Here $d,k$ are powers of two, $4\le k\le d/2$, and $q$ is an odd prime.
We bound the centered coefficient $\ell_1$ norm of each challenge by $T\ge2$.
Call a family \emph{noncanonical} if even one of its elements lies
outside $S_k$. Our results apply to the constant coefficient and, with
an explicit exceptional probability, to a random multilinear opening
point. The following table gives a numerical instance of the bounds.

\begin{table}[t]
\centering\small
\caption{Largest noncanonical challenge set at width $k=128$, degree
$d=512$, $q=2^{64}-59$ and $T=56$. Each row permits a different
encoding. The two-factor row assumes $1\in\lin_{\F_q}\C$.
The last column is $\log_2|\C|$ at the maximum.}\label{tab:separation}
\begin{tabular}{@{}llr@{}}\toprule
Required output from the bound state & Maximum & Bits\\\midrule
One scalar $\ell(cz)$ & $L(k,T)$ & 200.86\\
One scalar $\ell(cc'z)$ & $\max\{L(k/2,T),W(k,T)\}$ & 148.28\\
Updated state $H(cz)$ & $W(k,T)$ & 126.62\\
\bottomrule\end{tabular}
\end{table}

\paragraph{Exact threshold for an update (Theorem~\ref{thm:sharp}).}
Suppose $(2T)^{d/f}<q$, where $f=\operatorname{ord}_{2d}(q)$.
Let $L(k,T)$ count integer vectors in the radius-$T$ Lee ball in
$k$ coordinates. A width-$k$ state supports at most $L(k,T)$ challenges,
and the full Lee ball in $S_k$ attains this count. If the family
escapes $S_k$, its exact maximum drops to
\[
 W(k,T)=\#\bigl\{a\in\mathbb Z^k:
             |a_0|+2\textstyle\sum_{i=1}^{k-1}|a_i|\le T\bigr\}.
\]
There are precisely two maximizing families. They arise from the two
maps $Y\mapsto\pm Y^{-1}$ on $S_{2k}$, where $Y=X^{d/(2k)}$.
Both have invertible differences. At the parameters of
Table~\ref{tab:separation}, $2^{200}$ choices fit in $S_{128}$.
Every width-$128$ update at that count must use this subring.

\paragraph{Exact threshold for two factors (Theorem~\ref{thm:two}).}
Suppose the state need only answer $\ell(cc'z)$ for a pair chosen
after the state is fixed. Assume also that $q\equiv5\bmod 8$ and
$1\in\lin_{\F_q}\C$. Then
the largest noncanonical support at width $k$ has size
$B_2(k,T)=\max\{L(k/2,T),W(k,T)\}$. We classify every family attaining
the maximum, including ties. The new term is necessary. The Lee ball
on the first $k/2$ monomials generates the entire ambient ring, yet
its pairwise products have rank only $k-1$. Above $B_2$ those products
must span $S_k$.

\paragraph{A converse for Akita (Section~\ref{sec:akita}).}
For two specified root schedules, we keep the ambient ring, the dense
input domain, the opening map, the number of challenge choices and
the norm budget. Even allowing arbitrary alternative supports and
linear encodings, the optimal worst-case widths per block and claim
are $64$ and $128$. We also prove tight bounds of $128$ and $256$
base-field words for arbitrary exact encodings with self-contained
updates. These are lower bounds on the logical state. The size of an
argument authenticating it depends on the commitment and proof system.

\paragraph{Choosing parameters for a fold (Section~\ref{sec:application}).}
We give a separate folding step with an explicit norm certificate.
At arity $64$ with $2^{200}$ challenge choices, the certificate permits
$T\le113$. Width $64$ first becomes feasible at $T=105$, whereas a
noncanonical family at that width needs $T\ge207$. Replacing the
full-width evaluation by the width-$64$ partial reduces the witness
for seven terminal openings from $3{,}135$ to $487$ short ring elements.
We give the associated extraction bound under an explicit terminal
opening assumption. Section~\ref{sec:challenge} studies the cost of
dropping the update requirement, including randomized encodings on
short inputs.

\input{technical_overview}

\section{Evaluation Claims in a Ring Fold}\label{sec:hints}
Let $q$ be an odd prime, $\K=\F_{q^e}$, and $d$ a power of two. We
identify $\mathbf z\in\F_q^N$, $N=md$, with $m$ consecutive blocks
$z_b\in R_q=\F_q[X]/(X^d+1)$ by coefficient packing. Write $R_\K$
for the same quotient over $\K$. The matrix $S$ shifts each block
negacyclically, so $T_c=\sum_{a=0}^{d-1}c_a S^a$ acts by multiplication
by $c$. Norms refer to centered integer representatives. All logarithms
are to base two.

\subsection{The information fixed before the challenge}
Let $\ell\in\K^{1\times N}$ be a public row. For a multilinear
opening at $u$, the row is the Lagrange vector $\chi_u^\top$, with
the least significant index bit first. More generally a claim on a
public linear image $M_j\mathbf z$ has row
$\ell_j=\chi_u^\top M_j$. In either case the point is known when the
prover fixes the state.

\begin{figure}[ht]
\centering
\setlength{\fboxsep}{7pt}
\fbox{\begin{minipage}{0.93\linewidth}\small
\textbf{A local evaluation claim in a fold}\par\smallskip
\emph{Public data.} A row $\ell$, a challenge set $\C$, an encoding
$H\in\K^{w\times N}$, a row $a$ with $aH=\ell$, and matrices
$B_c\in\K^{w\times w}$ for $c\in\C$.\par\smallskip
\textbf{1. Bind.} For each source $\mathbf z_i$, the prover binds
$D_i=H\mathbf z_i$. The scalar claim is $aD_i$.\par\smallskip
\textbf{2. Challenge.} The verifier samples $c_i\in\C$ for each source
after the $D_i$ have been fixed.\par\smallskip
\textbf{3. Fold.} The new witness and the required state satisfy
\[
      \mathbf z'=\sum_iT_{c_i}\mathbf z_i,\qquad
      D'=\sum_i B_{c_i}D_i,\qquad D'=H\mathbf z'.
\]
If the $D_i$ are hidden, the protocol proves the state equation on
committed values.
\end{minipage}}
\caption{The local correctness requirement. The width $w$ counts
elements of $\K$ per source and claim.}\label{fig:state}
\end{figure}

\paragraph{Exact linear updates.}
We require correctness for every allowed multiplier and every block
input. Setting all other inputs to zero in Figure~\ref{fig:state}
gives the single-source condition
\begin{equation}\label{eq:update}
                     HT_c=B_cH\qquad\text{for all }c\in\C .
\end{equation}
Conversely, this identity suffices for every arity. The state can be
chosen anew at each opening point. The verifier may use arbitrary
public coefficients in decoding, but the only witness-dependent
information available to this update is the bound state. Whether the
prover correctly formed that state is a separate soundness question.

\paragraph{Scalar queries.}
For a multiplier set $\mathcal M$, a weaker requirement asks for just
$\ell T_v\mathbf z$ given $H\mathbf z$ and $v\in\mathcal M$. A
one-factor query takes $\mathcal M=\C$, and a two-factor query takes
$\mathcal M=\{cc':c,c'\in\C\}$. Both factors are chosen after the
encoding is fixed. We allow repeated factors. No coordinate of the
new state has to be recovered unless the scalar query asks for it.

Compressed $\Sigma$-protocols~\cite{sigma} and linear functional
commitments~\cite{orb} allow a prover to justify a specified linear form
on a committed vector. Here the verifier must answer every allowed
query using the same state, with no further message from the prover.

\subsection{The minimum width}
\begin{theorem}[Exact linear state dimension]\label{thm:rank}
Let the allowed inputs contain all base-field coordinate vectors.
For scalar queries on rows $\ell_1,\ldots,\ell_t$ and multipliers
$\mathcal M$, the minimum number of fixed $\K$-linear hints with linear
decoding is the dimension of
\[
           P(\mathcal M)=\lin_\K\{\ell_jT_v:j\in[t],\ v\in\mathcal M\}.
\]
Given previously authenticated hints spanning $P_0$, the minimum
additional count for these queries is $\dim(P(\mathcal M)+P_0)-\dim P_0$.
For an exact linear update recovering all $\ell_j$, the minimum width
is $\dim P(\F_q[\C])$, where $\F_q[\C]$ is the unital algebra
generated by $\C$.
\end{theorem}
\begin{proof}
Correctness on coordinate vectors forces the decoding equation
$b_{j,v}H=\ell_jT_v$. Thus the rows of $H$ must span $P(\mathcal M)$.
A basis suffices, and extending a basis of $P_0$ gives the additional
count.

For an update, the row space contains every $\ell_j$ and is invariant
under right multiplication by every $T_c$ by~\eqref{eq:update}. It
therefore contains all product rows, including the empty product.
Their span is $P(\F_q[\C])$. Conversely, this space is invariant.
Choose its basis as the rows of $H$ and express each row of $HT_c$
in that basis to obtain $B_c$.
\end{proof}

\paragraph{When the multiplier determines the rank.}
For one block and $\ell z=\ct(z)$ the row of $v$ is
$(v_0,-v_{d-1},\ldots,-v_1)$. Thus the pairing $(v,z)\mapsto\ct(vz)$
is nondegenerate. We call a row \emph{regular} if $v\mapsto\ell T_v$
is injective on $R_\K$. At any regular row, scalar extension preserves
the rank of base-field multipliers. Writing $U=\lin_{\F_q}\C$ and
$U^2=\lin_{\F_q}\{xy:x,y\in U\}$, we get the three exact costs
\begin{equation}\label{eq:costs}
 w_1=\dim_{\F_q}U,\qquad w_2=\dim_{\F_q}U^2,\qquad
 w_{\rm upd}=\dim_{\F_q}\F_q[\C].
\end{equation}
Corollary~\ref{cor:regular} quantifies how often a multilinear row is
regular. The algebra in~\eqref{eq:costs} always contains $1$, even
when the sampler never outputs $1$. By contrast, adjoining $1$ can
change the two-factor cost.

\paragraph{What the rank costs in bits.}
For a base-field constant-coefficient claim put $r=w_{\rm upd}$.
Even an arbitrary exact encoding with updates valid on all inputs and
reachable products needs at least $q^r$ distinct states on unrestricted
blocks. Indeed, choose $r$ independent product rows. Iterating the
public update recovers all their answers, and the answer vector
ranges over $\F_q^r$. Storing these answers attains the bound. For
inputs from a coefficient alphabet of size $v$, varying $r$ pivot
coordinates gives at least $v^r$ states. The full Lee ball in $S_r$
attains this lower bound whenever it contains the $r$ basis monomials,
since the product queries then read just those coordinates up to signs.

\paragraph{A scalar can fail even for one query.}
Take $d=64$, $z=X^{63}$, and $c=X+\cdots+X^{15}$. The multilinear
opening at the Boolean origin gives $0$ on $z$ and $-1$ on $cz$.
For a variable opening point, evaluate the two rows on $1$ and
$X^{63}$. The resulting determinant is $-1$ at the origin and has
total degree at most $2\log_2 d$. By Schwartz--Zippel~\cite{schwartz,zippel},
the rows at a uniform point are independent except with probability
at most $2\log_2(d)/|\K|$.

\input{rigidity}
\input{akita_application}
\input{projected_fold}

\section{Scalar Queries at a Fixed Opening Point}\label{sec:challenge}
A prover who only answers a scalar query may discard information
needed for the next fold. How much does this save? We first optimize
a single query for ternary challenges, then follow the same encoding
problem as the number of factors grows. Throughout this section the
point stays fixed and the verifier requests just the final scalar.

\subsection{One challenge with a ternary alphabet}
A challenge set is \emph{difference-invertible} if every two distinct
members differ by a unit. This restriction can already rule out an
ambient ring. Projection onto any degree-$f$ field factor is injective
on such a set, giving $|\C|\le q^f$. For the Goldilocks prime
$q=2^{64}-2^{32}+1$ and $d=64$ the polynomial $X^{64}+1$ splits
completely. No choice of evaluation extension can raise the bound
$|\C|\le q<2^{64}$.

\begin{theorem}[Sharp ternary count for a coefficient readout]\label{thm:trade}
Consider one block ($m=1$) and $\ell=e_0^\top$. Suppose all challenge
coefficients lie in $\{-1,0,1\}$ with Hamming weight at most $T$. If $k$ fixed
linear hints suffice in Theorem~\ref{thm:rank}, then
\[
  |\C| \;\le\; V(k,T) := \sum_{j=0}^{\min(k,T)} 2^j \binom{k}{j}.
\]
For $1\le T$ and $1\le k\le f_{\min}$, where $f_{\min}$ is the least irreducible
factor degree of $X^d+1\bmod q$, equality is attained by a difference-invertible
family whose $\ell_1$ norm (and hence coefficient $\ell_\infty$-norm expansion)
is at most $T$.
\end{theorem}
\begin{proof}
The row $e_0^\top T_c=(c_0,-c_{d-1},\dots,-c_1)$ has entries in $\{-1,0,1\}$, so
the $\K$-rank of $\{e_0^\top T_c:c\in\C\}$ equals its $\F_q$-rank, which is at
most $k$. Hence there exist at most $k$ pivot coordinates on which projection is
injective on $\C$. Every projected vector lies in $\{-1,0,1\}^k$ with Hamming
weight at most $T$, yielding $|\C|\le V(k,T)$. For attainment, take all ternary
polynomials of degree $<k\le f_{\min}$ and weight at most $T$. Every nonzero
coefficient of a difference lies in $\{\pm1,\pm2\}$ and remains nonzero modulo $q$.
Every nonzero difference has degree $<f_{\min}$, hence is coprime
to $X^d+1$ and is a unit.
\end{proof}

\paragraph{Concrete partially splitting ring.}
Let $q=2^{64}-59$ and $d=512$. Direct computation (verified by a recursive Lucas
primality certificate in \texttt{check\_algebra.py}) shows $q$ is prime and
$\operatorname{ord}_{1024}(q)=256$ ($q^{128}\equiv 513$, $q^{256}\equiv 1\bmod 1024$),
so $X^{512}+1$ factors into two irreducible polynomials of degree $f_{\min}=256$
over $\F_q$. Table~\ref{tab:challenge} lists the minimum $k\le 256$ achieving
$V(k,T)\ge 2^{200}$.

\begin{table}[t]
\centering
\caption{Minimum linear hints $k$ for $|\C|=V(k,T)\ge 2^{200}$ in
$R_q=\F_q[X]/(X^{512}+1)$ ($q=2^{64}-59$, $f_{\min}=256$).}\label{tab:challenge}
\begin{tabular}{rrr}
\toprule
Expansion budget $T$ & Minimum linear hints $k$ & $\log_2 V(k,T)$ \\
\midrule
42 & 245 & 200.203 \\
48 & 192 & 200.111 \\
64 & 140 & 200.125 \\
80 & 128 & 200.416 \\
96 & 127 & 201.274 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The readout after several ring challenges}
Let $g=X^d+1$, and write the $\K$-linear readout as
$\ell z=\ct(\sum_b f_b z_b\bmod g)$ in $R_\K$ via the nondegenerate
coefficient pairing. Set $a=\gcd(g,f_1,\ldots,f_m)$ (monic) and
$s=d-\deg a$. Here $s$ measures how many independent multipliers remain
visible to the row. The low-degree support used above gives a simple
expression for the rank at every horizon.

\begin{theorem}[Finite-horizon readout dimension]\label{thm:horizon}
For $2\le k\le d$, suppose the challenge family is contained in
$\K[X]_{<k}$ and contains $1,X,\ldots,X^{k-1}$. Then
the minimum number of fixed $\K$-linear hints answering all products of
$h\ge 1$ challenges is $\min\{s,\,1+h(k-1)\}$, while a readout state
supporting arbitrary horizons has dimension $s$.
\end{theorem}
\begin{proof}
Because every integer from $0$ to $h(k-1)$ can be written as a sum of
$h$ integers in $\{0,\ldots,k-1\}$, the $h$-fold products span all
residues of degree at most $h(k-1)$. Varying one input block at a time,
nondegeneracy of the constant-term pairing shows that a multiplier $v$
induces the zero row if and only if $g\mid vf_b$ for every $b$. By
B\'ezout's identity, $a$ is a polynomial combination of $g$ and the
$f_b$, so these divisibilities are equivalent to $g\mid va$ (since
$a\mid f_b$ for all $b$). The kernel is therefore the ideal $(g/a)$,
whose monic generator has degree $s$, yielding the claimed rank and, by
Theorem~\ref{thm:rank}, a matching hint basis.

For arbitrary horizons, set $D=\sum_b f_b z_b\bmod g$. Its canonical
representative lies in $(a)$, so storing the $s$ coefficients of $D/a$
suffices. On challenge $c$, the verifier updates
$D/a\mapsto c(D/a)\bmod(g/a)$ publicly and multiplies back by $a$ to
recover the correlation in $R_\K$, realizing the limiting dimension even
when the readout has a nontrivial annihilator.
\end{proof}
\paragraph{How quickly does the saving disappear?}
At the coefficient readout we have $a=1$, so the extremal family of
Theorem~\ref{thm:trade} at $k=140$ requires $140, 279, 418,$ and $512$
hints at horizons $1,2,3,$ and $4$, respectively (degenerate matrix rows
may yield a smaller rank $s$).

\subsection{Arbitrary encodings of a short input}
The preceding ranks count linear hints over $\K$. A block of small
coefficients may admit a much shorter bit representation. For the
ternary family we can isolate exactly which input coordinates any
encoder must preserve.
\begin{theorem}[Short inputs and randomized encodings]\label{thm:bits}
Consider the coefficient readout of a single block and the attaining
challenge family of Theorem~\ref{thm:trade}, with $z$ ranging over
$\mathcal S^d$ for a subset $\mathcal S\subseteq\F_q$ of $v\ge 2$ allowed
coefficients. At horizon $h$, put $r=\min(d,1+h(k-1))$. Any exact
pre-challenge encoding—even a nonlinear one—requires at least $v^r$
distinct states, and this bound is tight. Suppose instead that, before
learning the query, an encoder outputs a single fixed-length $b_0$-bit
state using independent public randomness and answers \emph{each}
product query with error at most $\delta\le 1-1/v$ on uniform $z$
(taken over all algorithmic randomness). Then
\[
 b_0\ \ge\ r\,[\log_2 v - h_2(\delta) - \delta\log_2(v-1)],
\]
where $h_2$ denotes binary entropy.
\end{theorem}
\begin{proof}
Each monomial query $1,X,\ldots,X^{r-1}$ reads a distinct input
coordinate up to a public sign and can be formed as a product of $h$
challenges (padding unused factors with $1$). Any two inputs differing on
one of these $r$ coordinates must therefore map to distinct exact
states. Conversely, since every allowable product has degree at most
$h(k-1)$ before reduction, storing those $r$ coordinates achieves
equality.

For the randomized bound, let $Z$ be the uniform $r$-tuple of queried
coordinates, $V$ the encoded state, and $U$ the independent public coins.
For each coordinate $j$, the product query reading $Z_j$ admits an
optimal deterministic decoder from $(V,U)$ with error at most $\delta$.
Revealing its error indicator leaves at most $v-1$ candidates upon an
error, so Fano's inequality~\cite[Theorem~2.10.1]{cover} gives
$H(Z_j\mid V,U)\le h_2(\delta)+\delta\log_2(v-1)$. Hence
\[
 b_0\ \ge\ I(Z;V\mid U)
 = r\log_2 v - H(Z\mid V,U)
 \ \ge\ r\log_2 v - \sum_{j=1}^{r} H(Z_j\mid V,U).
\]
Note that this requires only a marginal error bound per query, without
assuming simultaneous decoding across all $r$ coordinates.
\end{proof}
For example, with $k=140$, $h=1$ and centered coefficients in
$[-256,256]$, the exact state has $513^{140}$ possible values. A
fixed-length encoding needs $\lceil140\log_2 513\rceil$ bits. The
argument charges the entire witness-dependent state available to the
decoder. Extra authenticated hints would have to be included in it.

\paragraph{Consequences for protocol design.}
Before choosing the challenge alphabet, one must specify what the
verifier will do with the answer. In the same degree-$512$ ring, the
norm-$56$ ball on $1,X,\ldots,X^{126}$ gives
$\log_2 L(127,56)=200.247$ bits of support. A single query costs
$127$ hints, a pair costs $253$, and exact updates cost $512$.
Taking all $128$ monomials spaced four positions apart gives the
$128$-dimensional subring and supports all three tasks at width $128$.
The difference comes from the products that the verifier can ask for.

\clearpage
\appendix
\renewcommand{\theHsection}{app.\Alph{section}}

\input{protocol_appendix}
\end{document}

%% file: technical_overview.tex
\subsection{Proof ideas}\label{sec:overview}
\paragraph{Which queries does the prover implicitly answer?}
Fix an opening point and vary a single source block. With $T_c$ denoting
multiplication by $c$, the verifier's update rule says $HT_c=B_cH$.
If a row $\ell$ is recoverable from $H$, so is $\ell T_c$. Applying the
same argument to this new row gives $\ell T_cT_{c'}$, and inductively
all product queries. This is a consequence of the matrix identity
at the current point. It requires no access to a second protocol
transcript. At the constant coefficient, sending a multiplier to its
query row just permutes and signs its coefficients. The least width
is therefore the dimension of $\F_q[\C]$.

Pivot coordinates immediately bound the number of short vectors in
a dimension-$k$ space by $L(k,T)$. This argument cannot distinguish
the first $k$ monomials from the $k$ equally spaced monomials in $S_k$.
Both supports attain the same count for a single query. Only the
second is closed under multiplication. To exploit closure, we need to
describe which low-dimensional algebras short elements can generate.

\paragraph{Lifting a tuple of challenges.}
Lift the coefficients to centered integers and write $X=\zeta_{2d}$.
The usual short-difference norm argument rules out the vanishing of a
nonzero difference modulo a prime above $q$. We apply the argument
to \emph{all conjugates} of the lifts. Two embeddings agree on the
whole tuple of challenges after reduction exactly when they agreed
before reduction. Counting classes of indistinguishable embeddings
identifies the dimension of the finite algebra with the degree of a
number field.

The Galois group now restricts every challenge to $S_{2k}$. To fit in
dimension $k$, the tuple must be fixed by a nontrivial involution.
One choice forces all odd coefficients to vanish, giving $S_k$. The
other two pair the nonconstant coefficients up to signs. For example,
in $\F_q[Y]/(Y^8+1)$ the inversion $Y\mapsto Y^{-1}$ fixes
$Y-Y^7$. Giving the coefficient of $Y$ magnitude one already spends
two units of norm. Each nonconstant free coefficient has this cost,
which accounts for the weight two in $W(k,T)$.

\paragraph{Forcing closure from a single product space.}
If the verifier asks only for $\ell(cc'z)$, the rank bound applies to
$V=U^2$, where $U=\lin_{\F_q}\C$. The obstruction is that $V$ need
not be an algebra. When $q\equiv5\bmod8$, each of the two field
projections reads coefficient pairs as $a\pm\iota b$, with
$\iota^2=-1$. The norm bound makes this pairing injective on short
vectors. More than $L(k/2,T)$ challenges force $\dim U>k/2$ and force
\emph{both} projected dimensions above $k/4$.

We enlarge $U$ by the stabilizer of $V$. Its square stays equal to $V$,
while its dimension now satisfies a divisibility constraint.
Combining this constraint with a product-space inequality forces $V$
to be an algebra of dimension $k$. The preceding lifting argument
then applies. Below the point where closure is forced, equality in
the pivot count identifies exactly the remaining extremizers.

\subsection{Relation to prior work}
\paragraph{Folding over fields and rings.}
In Nova~\cite{nova}, folding combines two instances of a relaxed
constraint system. HyperNova~\cite{hypernova} folds multiple instances
of customizable constraint systems (CCS)~\cite{ccs}, and
ProtoStar~\cite{protostar} derives accumulation schemes from protocols
with special soundness. Over a field, scalar multiplication commutes
with every linear evaluation. In lattice folding, the analogous
calculation depends on how the witness is packed.

LatticeFold and LatticeFold+~\cite{lf,lfp} address the growth of
opening norms and the cost of proving shortness. Symphony~\cite{symphony}
studies high-arity folding. Lova~\cite{lova} works over unstructured
lattices and uses an exact Euclidean norm proof. Our question arises
when a ring element acts on a block of coefficients. Even with ideal
opening checks, a verifier
updating an evaluation must know how the ring acts on it. For Akita's
coefficient packing~\cite[Sec.~5.3, Eqs.~(55)--(63)]{akitapaper}, the
partial evaluation gives an upper bound on this cost. We fix the packing
and the scalar claim, then minimize over encodings and challenge sets.
Applying the same test to the CCS embedding of SuperNeo~\cite{neo}
would require computing the evaluation rows for that embedding.

\paragraph{Lattice polynomial commitments.}
Greyhound~\cite{grey} combines an evaluation protocol with
LaBRADOR~\cite{labrador}. Hachi~\cite{hachi} uses ring switching and
sum-check to handle extension-field evaluations. Maltese~\cite{maltese}
uses folding and sum-check to control norm growth in a tree of Ajtai
hashes. A related linear representation appears in Grand
Danois~\cite{grand}, which expresses multiplication by a fixed ring
element as a rotation matrix. We let the multiplier vary after the
prover commits. The span of the resulting evaluation rows determines
how much information the verifier needs for all possible challenges.

\paragraph{Short challenges.}
Lyubashevsky and Seiler~\cite{ls} give a norm criterion for invertibility
in partially splitting cyclotomic rings. Attema, Cramer and
Xing~\cite{acx} study short units in more general number fields.
Albrecht and Lai~\cite{subtractive} analyze the slack incurred when
solving Vandermonde systems over cyclotomic integers. Kloo{\ss} et
al.~\cite{rokpaper} also construct subtractive sets in maximal real
subfields. This last setting occurs naturally in our classification.
One maximizing family is fixed by ordinary inversion. The other is
fixed by signed inversion. In each case we maximize
the number of short challenges subject to a bound on the dimension
of the algebra they generate modulo $q$.

\paragraph{Growth under multiplication.}
Hou, Leung and Xiang~\cite{hlx} proved a linear Kneser theorem for
field extensions under a separability hypothesis. Bachoc, Serra and
Z\'emor~\cite{bsz} removed that hypothesis. Beck and Lecouvey~\cite{beck}
study product spaces in associative algebras. For our two-factor bound,
splitting the ring turns multiplication into the coordinatewise product
of codes. This lets us apply the theorem of Mirandola and
Z\'emor~\cite{kneser} directly. Appendix~\ref{sec:harness} gives the
alternative dimension argument used in our Lean formalization.

%% file: rigidity.tex
\section{When Do Short Challenges Force a Subring?}\label{sec:rigid}
For $j\mid d$, let $S_j=\F_q[X^{d/j}]\subseteq R_q$.
For a subspace $P\subseteq R_q$ write
$\mathcal B_T(P)=\{c\in P:\|c\|_1\le T\}$. Throughout this section
the readout is the constant coefficient. By~\eqref{eq:costs} the
same widths apply at any regular point.

Two counts govern the choice of challenges. Choosing the nonzero
positions, their signs, and positive magnitudes of sum at most $T$
gives the usual Lee-ball volume $L(j,T)$~\cite{etzion}.
Charging twice for each nonconstant coordinate
gives the second.
\begin{align*}
 L(j,T)&=\sum_{i=0}^{\min(j,T)}2^i\binom ji\binom Ti,\\
 W(j,T)&=\sum_{a=-T}^T L\bigl(j-1,\lfloor(T-|a|)/2\rfloor\bigr).
\end{align*}
When $2T<q$, these integer counts apply without wraparound. A
dimension-$r$ subspace admits an injective projection onto $r$
coefficient positions, so its short vectors number at most $L(r,T)$.
For one scalar query this bound is sharp even outside $S_k$. The
ball on $1,X,\ldots,X^{k-1}$ has rank $k$ and contains $X$.
We next determine the cost of requiring an update.

\subsection{Optimal challenge sets for an exact update}
The following lemma is the point at which shortness enters the
algebra argument. We need to count independent product queries after
reduction modulo $q$. It suffices to know which embeddings of a
number field agree on the generators.

\begin{lemma}[Lifting the generated algebra]\label{lem:lift}
Let $E/\mathbb Q$ be a finite Galois extension of degree $n$.
Let $q$ be an unramified prime of residue degree $f$, and let
$C\subset\mathcal O_E$ be a finite set with $|\sigma(c)|\le T$ for
every embedding $\sigma$ and $c\in C$. If $(2T)^{n/f}<q$, then
\[
 \dim_{\F_q}\F_q[\bar C]=[\mathbb Q(C):\mathbb Q]
        \qquad\text{in }\mathcal O_E/q\mathcal O_E.
\]
Conjugates of elements of $C$ that agree modulo a prime above $q$
already agree in $E$. In particular, distinct elements of $C$ have
invertible difference after reduction.
\end{lemma}
\begin{proof}
A nonzero difference $\alpha=\sigma(c)-\tau(c')$ has nonzero
integer norm of magnitude at most $(2T)^n$. If $\alpha$ belonged to
a prime above $q$, then $q^f$ would divide that norm, a contradiction.
This proves the claim about differences.

Fix a prime above $q$ and an embedding of its residue field into
$\overline{\F}_q$. Since $q$ is unramified, the residue algebra
splits over $\overline{\F}_q$ into $n$ factors indexed by the
reductions of the embeddings of $E$. Group these factors by the
tuple of values they assign to $\bar C$. By the norm argument, two
tuples coincide exactly when the embeddings agree on $\mathbb Q(C)$.
There are consequently $[\mathbb Q(C):\mathbb Q]$ classes.

The generated algebra consists of all functions constant on these
classes. Indeed, fix a class and, for each other class, select a
generator distinguishing the two. Affinely rescale it to take values
one and zero on the respective classes. Multiplication of these
functions gives the indicator of the chosen class. The indicators
form a basis, and extension of scalars preserves the dimension.
\end{proof}

\begin{theorem}[Sharp bound for a reusable state]\label{thm:sharp}
Let $d,k$ be powers of two with $4\le k\le d/2$. Let $q$ be an odd
prime, $f=\operatorname{ord}_{2d}(q)$, and $T\ge2$ an integer with
$(2T)^{d/f}<q$. Among all $\C\subseteq\mathcal B_T(R_q)$ with
$w_{\rm upd}\le k$, the maximum size is $L(k,T)$.

If $\C\not\subseteq S_k$, then $\C$ lies in the fixed algebra of
one of the two involutions on $S_{2k}$ given by
\[
              Y\longmapsto Y^{-1}\quad\text{or}\quad
              Y\longmapsto -Y^{-1},\qquad Y=X^{d/(2k)}.
\]
The maximum size under this restriction is $W(k,T)$, attained
precisely by the full radius-$T$ balls in those two fixed algebras.
All the displayed bounds are attained with invertible differences.
\end{theorem}
\begin{proof}
Put $A=\F_q[\C]$. Equation~\eqref{eq:costs} gives
$r=\dim_{\F_q}A=w_{\rm upd}\le k$. The pivot count gives
$|\C|\le L(r,T)\le L(k,T)$. The ball $\mathcal B_T(S_k)$ contains
every basis monomial of $S_k$ and attains the bound. Adjoining $1$
to any sampler leaves $A$ unchanged.

\emph{Restricting the support.}
Lift every challenge to $E=\mathbb Q(\zeta_{2d})$ using centered
coefficients. Every conjugate has magnitude at most $T$. The cyclotomic integral basis and splitting law~\cite[Chap.~2]{washington}
give $\mathcal O_E=\mathbb Z[\zeta_{2d}]$ and residue degree $f$ at $q$.
Lemma~\ref{lem:lift} gives $r=[E_0:\mathbb Q]$ for the field $E_0$
generated by the lifts, together with invertibility of differences.
Write
\[
   G=\operatorname{Gal}(E/\mathbb Q)
     \simeq(\mathbb Z/2d)^\times=\langle-1\rangle\times\langle5\rangle,
   \qquad H=\operatorname{Gal}(E/E_0).
\]
The order $r$ of $G/H$ is a power of two at most $k$, hence divides
$k$. Thus $\langle5^k\rangle\subseteq H$. This subgroup has order
$d/(2k)$ and is the kernel of reduction modulo $4k$, since
$v_2(5^k-1)=2+\log_2 k$. Its fixed field is
$\mathbb Q(\zeta_{2d}^{d/(2k)})$. Uniqueness in the power basis
therefore places every challenge in $S_{2k}$ after reduction.

\emph{Identifying the extremizers.}
The image of $H$ modulo $4k$ has order $2k/r\ge2$. It contains an
involution, necessarily one of $1+2k,-1,2k-1$. The first sends
$Y$ to $-Y$ and would put every challenge in $S_k$. For either
remaining choice write $Y\mapsto\epsilon Y^{-1}$ with
$\epsilon\in\{1,-1\}$. Since $Y^{2k}=-1$ and $k$ is even, every
fixed element has the unique form
\[
        a_0+\sum_{j=1}^{k-1}a_j
                    \bigl(Y^j-\epsilon^jY^{2k-j}\bigr).
\]
Its norm is $|a_0|+2\sum_{j=1}^{k-1}|a_j|$ on centered lifts. Each
fixed algebra has dimension $k$ and exactly $W(k,T)$ short elements.
The ball contains the displayed basis because $T\ge2$. The pair at
$j=1$ both witnesses escape from $S_k$ and distinguishes the balls.
Equality in the count forces the entire ball.
\end{proof}

\paragraph{Example.}
For $(q,d,k,T)=(101,8,4,2)$ each noncanonical ball has five possible
constants and six signed basis pairs, hence $11$ elements. The
canonical ball has $41$. A twelfth challenge forces $S_4$ if the state
must update. Yet the $13$ short elements on $1,X$ still fit in width
four for two-factor queries, since their products lie in the span of
$1,X,X^2$.

\subsection{Optimal challenge sets for two-factor queries}
A two-factor query only constrains the product space $U^2$. The next
theorem gives a threshold for $U^2$ to become an algebra and a second
threshold for that algebra to be $S_k$.

\begin{theorem}[Sharp two-factor threshold]\label{thm:two}
Let $d,k$ be powers of two with $4\le k\le d/2$, let $q\equiv5\bmod8$
be prime, and take an integer $T\ge2$ with $(2T)^2<q$.
Suppose $\C\subseteq\mathcal B_T(R_q)$, $1\in U=\lin_{\F_q}\C$,
and $w_2=\dim_{\F_q}U^2\le k$.
\begin{enumerate}[leftmargin=*,nosep]
\item If $|\C|>L(k/2,T)$ then $U^2=\F_q[\C]$ has dimension $k$.
\item The largest size of a noncanonical family is
\begin{equation}\label{eq:two-threshold}
               B_2(k,T)=\max\{L(k/2,T),W(k,T)\}.
\end{equation}
In particular, $|\C|>B_2(k,T)$ forces $\C\subseteq S_k$ and $U^2=S_k$.
\end{enumerate}
All noncanonical maximizers have invertible differences. They are the
following families, including both types in case of a tie.
\begin{itemize}[leftmargin=*,nosep]
\item If $L(k/2,T)=B_2(k,T)$, take the full Lee ball on a set of
monomials with exponents $A\subseteq\mathbb Z/d\mathbb Z$ satisfying
\[
    0\in A,\quad |A|=k/2,\quad |A+A|\le k,\quad
    A\not\subseteq (d/k)\mathbb Z/d\mathbb Z .
\]
\item If $W(k,T)=B_2(k,T)$, take either ball from Theorem~\ref{thm:sharp} fixed by signed inversion.
\end{itemize}
\end{theorem}

\begin{proof}
Set $V=U^2$. We first lower bound the dimensions seen in the two
field factors. We then prove that a small product space with these
dimensions is closed under multiplication. All dimensions in the
proof are over $\F_q$.

\emph{Recovering two coefficients from one.}
Since $\operatorname{ord}_{2d}(q)=d/2$ and $-1$ has a square root
$\iota$ in $\F_q$, the Chinese remainder theorem gives
\[
         R_q\simeq K_+\times K_-,\qquad
         K_\pm=\F_q[X]/(X^{d/2}\mp\iota).
\]
The $j$th coefficient of $\pi_\pm(c)$ is
$c_j\pm\iota c_{j+d/2}$ for $0\le j<d/2$. If two short vectors
agree in that coefficient, their integer differences $a,b$ at the
two positions satisfy $q\mid a^2+b^2$. But
$a^2+b^2\le(|a|+|b|)^2\le(2T)^2<q$, so $a=b=0$.
Each projection is injective on the ball. In particular, any nonzero
difference has two nonzero field components and is a unit.

Let $r=\dim U$ and $r_i=\dim\pi_i(U)$ for $i\in\{+,-\}$.
A choice of $r_i$ pivots in the image identifies the projected
challenge, hence the original one. Keeping the $2r_i$ corresponding
original coefficients preserves injectivity and cannot increase
the norm. Applied also to $U$ itself, the pivot count gives
\begin{equation}\label{eq:pivot-two}
 |\C|\le L(r,T),\qquad |\C|\le L(2r_i,T)\quad(i=+,-).
\end{equation}
Thus $|\C|>L(k/2,T)$ implies $r>k/2$ and $r_i>k/4$ for both factors.

\emph{A dimension claim.}
Let $D$ be a subspace containing $1$ in a finite product of finite
extensions of $\F_q$. Put $P=D^2$ and
$H=\operatorname{Stab}(P)=\{a:aP\subseteq P\}$. Suppose $H$ is a
field of power-of-two dimension $h$. For a power of two $m$, we claim
\[
       \dim D>m/2,\quad \dim P\le m
          \quad\Longrightarrow\quad H=P,\quad \dim P=m .
\]
Indeed $H\subseteq P$ since $1\in P$. Enlarge $D$ to the $H$-span
$D'=HD$. Then $(D')^2=HP=P$, and $h$ divides $\dim D'$.
By the linear Kneser inequality~\cite[Theorem~3.3]{kneser},
$\dim P\ge 2\dim D'-h$. To see that the inequality applies, extend
scalars to a splitting field. There the product is componentwise.
Both the product span and the stabilizer commute with this extension,
the latter because it is defined by linear equations. If $h<m$ then
$h\mid m/2$. Divisibility rounds the strict bound on $\dim D'$ up to
$m/2+h$, giving $\dim P\ge m+h$, a contradiction. Thus $h=m$.

\emph{Closure.}
Assume now $r>k/2$ and $r_i>k/4$ for both factors. The projections
of $H=\operatorname{Stab}(V)$ are finite subfields. The image under
$\pi_-$ of the kernel of $\pi_+|_H$ is an ideal in $\pi_-(H)$.
If the ideal is zero, $H$ embeds in $K_+$. Its dimension divides
$d/2$, so the claim with $m=k$ gives $V=H$ of dimension $k$.

Otherwise $H$ contains the entire second image on the second axis,
hence is the product of its images. The two coordinate idempotents
split $V=V_+\times V_-$ with $V_i=\pi_i(U)^2$. The stabilizer of
$V_i$ in $K_i$ is a subfield of power-of-two degree. If
$\dim V_i\le k/2$, the claim with $m=k/2$ shows that $V_i$ is a
field of dimension $k/2$. Both dimensions are therefore at least
$k/2$, and their sum is at most $k$. Equality holds in both, so
$V$ is again an algebra of dimension $k$.

Since $1\in U$, we have $U\subseteq V\subseteq\F_q[\C]$, proving
the first assertion. In this case Theorem~\ref{thm:sharp} bounds any
noncanonical family by $W(k,T)$ and classifies equality. Otherwise
\eqref{eq:pivot-two} gives the bound $L(k/2,T)$. Above $B_2$,
containment in $S_k$ and dimension $k$ give $V=S_k$.

\emph{Tightness.}
The coordinate ball on $A$ spans the corresponding monomials and
has product rank $|A+A|$, since wraparound changes only the sign.
Taking $A=\{0,\ldots,k/2-1\}$ gives rank $k-1$ and $L(k/2,T)$
challenges. Each signed-inversion ball spans its fixed algebra,
giving rank $k$ and $W(k,T)$ challenges.

\emph{Equality in the pivot count.}
It remains to treat a maximizing family with $r\le k/2$ or some
$r_i\le k/4$. By~\eqref{eq:pivot-two} it injects into at most $k/2$
coefficient positions. Strict monotonicity of $L(j,T)$ in $j$
forces exactly $k/2$ positions, say $A$, with every short projected
vector attained. For each $j\in A$, the projected vector $T e_j$
exhausts the budget, so its unique lift is $TX^j$.

For ordinary pivots these monomials span $U$. For paired pivots their
images span all $k/4$ selected coordinate axes, exhausting
$\pi_i(U)$. Every omitted projected coefficient must then vanish.
The sum-of-squares argument with the zero vector shows that both
original coefficients in each omitted pair vanish. Either way the
family is the entire coordinate ball on $A$. The unit, rank, and
escape requirements give exactly the three remaining tests on $A$.
\end{proof}

\paragraph{The role of short generators.}
For unrestricted subspaces the $3k/4$ boundary for spanning $S_k$ by
products remains sharp. Write $S_k\simeq K\times K$ with
$K=\F_{q^{k/2}}$. Then $K\times\F_{q^{k/4}}$ has dimension $3k/4$
and equals its own square. Theorem~\ref{thm:two} uses the additional
counting constraints on both projections of short generators.

\paragraph{Comparing the thresholds.}
Coordinate balls attain the larger count in the first row and
signed-inversion balls in the second.
\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
$k$ & $T$ & $\log_2 L(k/2,T)$ & $\log_2 W(k,T)$ &
$\log_2 B_2(k,T)$ & $\log_2 L(k,T)$\\\midrule
128 & 56  & 148.285 & 126.620 & 148.285 & 200.860\\
64  & 105 & 129.743 & 143.811 & 143.811 & 200.727\\\bottomrule
\end{tabular}
\end{center}
At $(k,T)=(128,56)$, two-factor queries allow about $21.66$ more bits of
noncanonical support than arbitrary reuse. At $(64,105)$ the maxima
coincide. In both rows a support of size $2^{200}$ forces $S_k$
under either query model. Section~\ref{sec:harness} gives an alternative
dimension argument used in the Lean proof.

\subsection{From coefficients to multilinear openings}
The preceding arguments use only the rank of the multiplier rows.
For a uniform opening point, we can compute the probability that
this rank is preserved for \emph{every} multiplier space at once.

\begin{corollary}[Random multilinear readouts have the same threshold]\label{cor:regular}
Let $d=2^b$, let $N$ be a power of two divisible by $d$, and put $Q=|\K|$. Sample the multilinear point $u\in\K^{\log_2 N}$
uniformly. The row on the directly packed table fails to be regular with probability
\[
 1-\prod_{\substack{0\le j<b\\ m_j\mid Q-1}}
 \left(1-\frac{\varphi(m_j)}{Q}\right),\qquad m_j=2^{b+1-j}.
\]
Outside this event, both threshold theorems apply simultaneously to every challenge family at $u$. At $d=512$ and
$\K=\F_{(2^{64}-59)^4}$, the exception probability is at most $14/Q$.
\end{corollary}
\begin{proof}
Within each block, the low-bit Lagrange weights correspond to the
polynomial factor $F_u(X)=\prod_{j<b}(1-u_j+u_j X^{-2^j})$, scaled by a
high-bit scalar factor. At least one high-bit factor is nonzero because
they sum to $1$. By nondegeneracy of the constant-term pairing, the
kernel of the multiplier-to-row map is precisely the annihilator of
$F_u$, which vanishes if and only if $F_u$ is a unit in $R_\K$. As
$\omega$ ranges over primitive $2d$-th roots of unity, $\omega^{-2^j}$
ranges over all primitive $m_j$-th roots, so at coordinate $j$ the
forbidden values are $u_j=1/(1-\alpha)$ for primitive $m_j$-th roots
$\alpha\in\K$. There are $\varphi(m_j)$ such values when $m_j\mid Q-1$
and zero otherwise. Independence across coordinates yields the product
formula. For $d=512$ and $\K=\F_{(2^{64}-59)^4}$, we have
$v_2(q^4-1)=4$, leaving only orders $4,8,16$ and hence $2+4+8=14$
forbidden index-value pairs in total.
\end{proof}

A protocol can sample a fresh point at the next step. Once it
requires~\eqref{eq:update} at the current point, the rank bound
already applies there. No assumption about the distribution of
later points is needed.

%% file: akita_application.tex
\section{Optimality of Akita's Packed Evaluation State}\label{sec:akita}
We apply the bounds to the direct coefficient packing of
Akita~\cite{akitapaper}. The optimization concerns one source block
and one opening claim. A competing design may change the challenge
support, its embedding into the ambient ring, the basis of the partial,
and its width. It must retain the dense input domain, the ambient
multiplication, the scalar opening map, and the prescribed support
and norm budgets. We first prove a lower bound against all such
designs. We then return to the concrete decoder to identify the
coordinate invisible to a single challenge.

\subsection{The claim bound before the fold}
We use $F=\F_q$ with $q=2^{64}-59$, $E=\F_{q^2}$ and
$R=F[X]/(X^D+1)$. Let $s$ be the partial width of the reference
schedule, $g=D/s=2h$ and $\iota(U)=X^g$. With $Q_p$ the position
weights, $G_a$ the digit recomposition coefficients, and $I_u,J_j$
the lane and tail weights at the public opening point, define
$L(z)=\sum_{j<s}[L(z)]_jU^j\in E[U]/(U^s+1)$. On one block the
scalar and update equations are
\begin{align}
 [L(z)]_j &= \sum_{p,a,u} Q_pG_aI_u[z_{p,a}]_{u+gj},
 & \ell(z)&=\sum_{j=0}^{s-1}J_j[L(z)]_j ,
 \label{eq:external-readout}\\
 L(T_{\iota(c)}z)&=M_c L(z),
 & M_c(v)&=cv\bmod(U^s+1).
 \label{eq:external-update}
\end{align}
In Akita's notation $(D,s,g)=(d_A,d_{\rm car},kh_{\rm car})$,
where $k=[E:F]=2$. Equations~(55)--(59) of~\cite{akitapaper} give
the split, partial and scalar recovery. Equations~(60)--(63) use
one challenge on both the source and the partial. In particular,
Eq.~(61) is~\eqref{eq:update} with $H=L$ and $B_{\iota(c)}=M_c$.
The companion specification gives the same maps~\cite{akitamaps,akita}.
Choosing Boolean block and position selectors isolates a single
arbitrary dense $F$-block after digit recomposition. This restriction
suffices for our lower bound.

\paragraph{Challenge budgets.}
Table~\ref{tab:roots} specifies the two \texttt{fp64\_dense} root
schedules at revision \texttt{d50f700}~\cite{akitapin}. Both have
empty precommitment lists, use the coefficient $\ell_\infty$ bound,
and have $h=4$. The shell $(a,b)$ has $a$ entries of magnitude one
and $b$ of magnitude two. The decoder uses the first $2^K$ signed
ranks. We count the support of one draw before any admission test
depending on the witness. The support count excludes proof of work.

\begin{table}[ht]\centering\small
\caption{Akita root parameters and the two counts in the converse.
The last two columns are rounded logarithms. The comparisons use
exact integers.}\label{tab:roots}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
Catalog key & $D$ & $s$ & $(a,b)$ & $K$ & $T$ &
$\log_2 L(s/2,T)$ & $\log_2 W(s,T)$\\\midrule
\texttt{final=16:1} &512&64&$(31,10)$&128&51&97.6214&93.4354\\
\texttt{final=14:1} &1024&128&$(31,0)$&129&31&105.4684&81.3872\\\bottomrule
\end{tabular}
\end{table}

\subsection{A lower bound against alternative samplers}
\begin{theorem}[Optimal widths for two Akita schedules]\label{thm:akita}
Fix a row of Table~\ref{tab:roots}. Let $\C\subseteq\mathcal B_T(R)$ have at least $2^K$ elements. For the scalar multilinear opening on arbitrary dense
blocks, an exact $E$-linear update valid at all opening points needs
width at least $s$ in the worst case. At width $s$ every challenge
lies in $S_s$.

Any fixed-size exact state, even with nonlinear encoding and update,
requires at least $2s$ base-field words in the worst case if the state
alone answers the claim and its updates are valid on all blocks and
reachable products. Akita attains both bounds.
\end{theorem}
\begin{proof}
\emph{A point that detects every multiplier.}
Choose the first lane coordinate $\xi\in E\setminus F$ and all other
inner coordinates zero. Select a block and position as above. On this
input the scalar row is
\[
           \ell(z)=(1-\xi)z_0+\xi z_1.
\]
Its multiplier $1-\xi+\xi X^{-1}$ is a unit. Otherwise a common root
with $X^D+1$ would be a primitive $2D$-th root in $E$, impossible
since $v_2(q^2-1)=3$. The point is therefore regular.

\emph{Counting challenges.}
Put $r=\dim_F F[\C]$. By~\eqref{eq:costs}, the update needs at
least $r$ elements of $E$. Both schedules have $q\equiv5\bmod8$,
residue degree $D/2$, and $(2T)^2<q$. Lemma~\ref{lem:lift} makes
$r$ a power of two. If $r<s$, then $r\le s/2$ and the pivot bound
gives $|\C|\le L(s/2,T)$. If $r=s$ and a challenge escapes $S_s$,
Theorem~\ref{thm:sharp} gives $|\C|\le W(s,T)$. Both possibilities
contradict Table~\ref{tab:roots}. Thus $r\ge s$ and equality forces
$F[\C]=S_s$.

\emph{Counting distinct states.}
An exact state determines the answers to all product queries.
If $r>s$, then $r\ge2s$. Choose $r$ independent product rows over
$E$ and $r$ independent columns. Varying those inputs over $F$ gives
at least $q^r\ge q^{2s}$ distinct answer vectors. If $r=s$, the
answers determine $\ell(T_{X^{gj}}z)$ for every $0\le j<s$. These
queries read disjoint coefficient pairs with weights $1-\xi,\xi$
up to a common wrap sign. The weights are independent over $F$,
so the answers range over $E^s$. In both cases the encoding must
distinguish at least $q^{2s}$ inputs. The partial in
\eqref{eq:external-readout} uses $s$ extension elements or $2s$ base
words and satisfies~\eqref{eq:external-update} at every point.
\end{proof}

\paragraph{Random opening points.}
Keep the selectors fixed and sample the inner coordinates uniformly.
The same base-word lower bound holds except with probability at most
$6/q^2+q^{-3}$. Indeed only orders four and eight contribute to
Corollary~\ref{cor:regular}, so the ambient multiplier is a unit
except with probability at most $6/q^2$. Its tail factor is then a
unit in $E[U]/(U^s+1)$ as well, by the faithful embedding.
For the case $r=s$ we also require the lane weights to span $E$ over
$F$. They sum to one, and summing the weights with bit $i$ set
recovers the $i$th lane coordinate. Thus one coordinate outside
$F$ suffices. All three lie in $F$ with probability $q^{-3}$.
On the joint good event the lane contraction is onto $E^s$ and the
tail shifts have rank $s$ over $E$, giving the same $q^{2s}$ count.

\paragraph{Two scalar factors suffice.}
At the point used in the proof, suppose we ask only for
$\ell(T_{cc'}z)$ and allow $s$ linear hints. If
$1\in\lin_F\C$, Table~\ref{tab:roots} gives $2^K>B_2(s,T)$.
Theorem~\ref{thm:two} now forces $\C\subseteq S_s$ and
$\lin_F\{cc':c,c'\in\C\}=S_s$. Both decoders meet the span condition.
At position rank zero, flipping the sign of the constant coefficient
produces two challenges whose difference is $2$.

This condition matters for alternative samplers. Multiply the whole
family by $X$. Its norm and size stay fixed, and its pairwise
products are multiplied by the unit $X^2$. The two-factor rank stays
the same, but the new span lies in $XS_s$ and misses $1$. Such a
shift cannot evade the update bound of Theorem~\ref{thm:akita}.

\subsection{The coordinate missed by a single challenge}
In either decoder every selected set of positions admits every sign
pattern, because the $a+b$ sign bits are the low bits of the rank.
Subtracting two choices of signs isolates any one occupied monomial.
The one-factor rank therefore equals the number of positions that
appear at least once. The decoder orders magnitude-one supports
colexicographically, comparing the largest index at which they differ.

At width $64$, the $87$ position bits cover all $\binom{64}{31}$
magnitude-one sets at magnitude-two rank zero. The one-factor rank
is already $64$. At width $128$, the decoder uses $2^{129-31}=2^{98}$
position ranks, with
\[
                \binom{126}{31}<2^{98}<\binom{127}{31}.
\]
The first $31$-set with maximum $j$ has rank $\binom j{31}$.
Consequently the one-factor span has basis $1,U,\ldots,U^{126}$.
The square contains this basis and $U\cdot U^{126}=U^{127}$.
Regularity at the test point makes the two query ranks $127$ and $128$.

\paragraph{Two inputs with identical one-factor answers.}
At that point the tail selector reads the constant coefficient.
Compare the partials $0$ and $U$. To realize $U$, set the source
coefficients at $g,g+1$ to one and all others to zero. Their two lane
weights sum to one. For each sampled $c$, $\deg c\le126$, so
$\ct(cU)=0$. The invisible coordinate of the \emph{partial} is the
coefficient of $U$.

Now take the all-positive outputs at position ranks $0$ and
$\binom{126}{31}$. They are
\[
 c=\sum_{i=0}^{30}U^i,\qquad
 c'=\sum_{i=0}^{29}U^i+U^{126}.
\]
Only the pair of exponents $1,126$ contributes to $U^{127}$ in
$cc'$. Since $U^{128}=-1$, we get
$\ct(cc'\cdot U)=-1$ and $\ct(cc'\cdot0)=0$.
A state that identifies the two inputs cannot update correctly under
$c$, since applying the scalar decoder for $c'$ to the updated state
would distinguish them. This answers the question from the introduction.

\subsection{What would it take to halve the width?}
The least possible norm budget at width $s/2$ follows from the pivot
count, with matching Lee balls in the half-width subrings.
\[
 L(32,101)<2^{128}\le L(32,102),\qquad
 L(64,43)<2^{129}\le L(64,44).
\]
Thus the two schedules would need budgets at least $102$ and $44$,
respectively. Changing these budgets would require a new analysis of
the outer protocol.

Keeping the alphabet $\{0,\pm1,\pm2\}$ imposes a further restriction.
At width $32$ the entire alphabet supplies at most $5^{32}<2^{128}$
choices, at any norm. At width $64$ the largest possible count is
\[
       \sum_{\substack{a+2b\le T\\a+b\le64}}
          \binom{64}a\binom{64-a}b2^{a+b}.
\]
This first reaches $2^{129}$ at $T=48$ and is attained in $S_{64}$.
With a single signed shell the minimum rises to $51$. Indeed,
$W(64,50)<2^{129}$ forces a candidate of budget at most $50$ into
$S_{64}$, where the largest such shell has only $128.396$ bits of
support. At budget $51$ the shell $(25,13)$ has $129.396$ bits and
can be truncated to $2^{129}$ choices. This differs from the
width-$64$ reference shell, which targets $2^{128}$.

\begin{remark}[Scope]
The bounds concern the partial in the direct coefficient packing
relation, before the quotient check and witness repacking. They do
not cover the terminal \texttt{EvaluationTrace} mode, a restriction
to base-field opening points, or additional witness-dependent side
information. They give no lower bound on proof bytes.
Appendix~\ref{sec:checks} describes the integer and decoder checks.
\end{remark}

%% file: projected_fold.tex
\section{Choosing the Evaluation Width of a Fold}\label{sec:application}
We now use the converse to choose parameters for a separate folding
step. The arity, commitment keys and digit representation are fixed.
The design variables are the challenge set and the width of the
evaluation committed for each column. We require $2^{200}$ choices per
challenge and an opening short enough to serve as input to the next
step. We measure the resulting witness for the terminal opening relation.

\subsection{Where the evaluation enters the transcript}
The incoming accumulator contains an Ajtai commitment $C_0$, a public
prefix $x_0$, a point $u_0$, and a commitment $E_0$ to a partial
evaluation. The prover decomposes the old opening into short digits
and supplies a committed range certificate. These digits, the fresh
inputs for a customizable constraint system (CCS)~\cite{ccs} and the auxiliary
columns form the sources $y_i$.
Two masked sum-checks~\cite{lfkn,libra} reduce the row constraints and consistency of
the old evaluation to claims on these sources at a common new point
$r_y$. Appendix~\ref{sec:protocol} specifies the relation.

\paragraph{A partial that commutes with the fold.}
Let $\Phi_u(z)$ be the ring correlation of the packed blocks with
their multilinear weights (Definition~\ref{def:phi}). Its constant
coefficient is $\widetilde z(u)$. For $s\mid d$, put $g=d/s$,
$Y=X^g$ and $S_{s,\K}=\K[Y]/(Y^s+1)$. The decomposition
$R_\K=\bigoplus_{a=0}^{g-1}X^aS_{s,\K}$ lets us project onto the
$a=0$ summand by $P_s$. For every $c\in S_s$,
\[
 \Psi_u=P_s\Phi_u,\qquad
 \ct(\Psi_u(z))=\widetilde z(u),\qquad
 \Psi_u(T_c z)=c\Psi_u(z).
\]
The last equality follows because multiplication by $c$ preserves
each summand. It also holds for the inverse of a challenge difference
that is a unit in $S_s$. This will let the extractor normalize a
difference of folded witnesses.

\begin{figure}[ht]
\centering
\setlength{\fboxsep}{7pt}
\fbox{\begin{minipage}{0.93\linewidth}\small
\textbf{Folding at width $s$}\hfill
$\mathcal P$ \emph{holds openings,} $\mathcal V$ \emph{samples coins.}
\par\smallskip
\textbf{1. Commit.} $\mathcal P$ binds the old digits and auxiliary
columns. Both parties fix the list of column commitments
$C_i^{\rm col}$ and public prefixes $x_i^{\rm col}$.\par\smallskip
\textbf{2. Reduce.} Run the row and projection sum-checks.
At their conclusion $\mathcal P$ sends $E_D$, binding all
$D_i=\Psi_{r_y}(y_i)$.\par\smallskip
\textbf{3. Challenge.} $\mathcal V$ samples
$(c_0,\ldots,c_{L-1})\gets\C^L$ independently and uniformly.\par\smallskip
\textbf{4. Respond.} Both parties compute $C'=\sum_i c_i C_i^{\rm col}$
and $x'=\sum_i T_{c_i}x_i^{\rm col}$. The prover sends $E'$ binding
$D'=\sum_i c_iD_i$.\par\smallskip
\textbf{5. Verify.} Check the terminal argument for the seven
openings and the six equations in~\eqref{eq:terminalA}. On success
output $(C',x',r_y,E')$. Otherwise reject.
\end{minipage}}
\caption{The commitment $E_D$ precedes the challenge. Two continuations
of this prefix must use the same partials, up to a binding failure.}
\label{fig:fold}
\end{figure}

\subsection{Optimizing the width under a norm certificate}
Take $q=2^{64}-59$, $d=512$, $\K=\F_{q^4}$, arity $64$ and radix
$2{,}049$. The certificate of Appendix~\ref{sec:params} bounds the
folded witness and randomness norms by $18{,}457T$ and $6{,}237T$.
Keeping both within $2{,}099{,}200$ allows $T\le113$.
At the Boolean origin the claim reads a constant coefficient, so
every exact linear update valid at all opening points costs at least
$\dim_{\F_q}\F_q[\C]$. This dimension is a power of two by
Lemma~\ref{lem:lift}, since $(2\cdot113)^2<q$ and $f=d/2$.

The pivot count and the construction above give a matching lower and
upper bound for all feasible budgets,
\[
      s_{\min}(T)=\min\{s:s\mid512,\ L(s,T)\ge 2^{200}\}.
\]
This remains optimal among encodings of arbitrary integer width,
since the dimension of the generated algebra must be a power of two. Full Lee balls
in $S_s$ achieve the upper bounds with invertible differences.
Writing $t_s$ for the smallest budget that suffices at width $s$,
we obtain the following intervals by exact integer comparison.

\begin{center}\small
\begin{tabular}{rrrrl}\toprule
$s$ & $t_s$ & $\log_2 L(s,t_s-1)$ & $\log_2 L(s,t_s)$ & $T$ giving minimum width $s$\\\midrule
512 & 32 & 197.393 & 202.396 & $32$--$39$\\
256 & 40 & 197.376 & 201.066 & $40$--$55$\\
128 & 56 & 198.599 & 200.860 & $56$--$104$\\
64  &105 & 199.894 & 200.727 & $105$--$113$\\\bottomrule
\end{tabular}
\end{center}
At the next smaller dimension ($s=32$), we still have
$L(32,113)<2^{134}$, while below $T=32$ even the ambient ring contains
fewer than $2^{200}$ short elements.

At width $64$ two different inequalities matter. The first,
$L(64,104)<2^{200}\le L(64,105)$, determines the least feasible
budget. The second, $W(64,113)<2^{150}$, forces every feasible
width-$64$ support into $S_{64}$ throughout the certified interval.
Indeed $W(64,206)<2^{200}\le W(64,207)$. Thus a noncanonical support
would need a budget of at least $207$. At $207$ both signed-inversion balls have enough elements. The lifting
hypothesis still holds there, but the norm certificate no longer applies.

\paragraph{Which opening gets smaller?}
Table~\ref{tab:application} holds the outer commitment layout fixed.
The largest message contains one partial for each of the $91$ source
columns. Six further messages authenticate the incoming and outgoing
evaluations, the digit evaluations, two masks and the intermediate
sum-check claims.
\begin{table}[tb]\centering
\caption{Opening witness for the same seven messages under a fixed outer
prefix at extension degree four.}\label{tab:application}
\begin{tabular}{lrrr}\toprule
Challenge family & Width $s$ & Norm $T$ & Short rings to open\\\midrule
Ternary, low-degree support & 512 & 64 & 3,135\\
Lee ball in $S_{128}$ & 128 & 56 & 855\\
Lee ball in $S_{64}$ & 64 & 105 & 487\\\bottomrule
\end{tabular}
\end{table}

In transcript order $E_0,E_{\rm dec},C_{g_1},E_v,C_{g_2},E_D,E'$, the lengths over $\F_q$ are
\[
(4s,\,8s,\,388,\,984,\,164,\,364s,\,4s).
\]
Each length $n_i$ costs $8\lceil n_i/512\rceil$ digit rings and
nine salt rings. Going from $s=512$ to $s=64$ changes the seven
block counts from $(4,8,1,2,1,364,4)$ to $(1,1,1,2,1,46,1)$.
The commitment $E_D$ alone accounts for $8(364-46)=2{,}544$ of
the $2{,}648$ rings saved. The ratio $3{,}135/487\simeq6.44$ measures
the reduction in opening-witness size. The outer commitment count
stays fixed, and the proof length depends on the terminal argument.

\subsection{Extraction from an accepting fold}
The algebraic width result is unconditional. Extraction for the
protocol in Figure~\ref{fig:fold} also depends on the terminal
argument. We state the required guarantee because the extractor
must revisit the same prefix several times.

\paragraph{Extraction interface.}
Consider a classical resettable prover. A terminal observer returns
verified openings or $\bot$ without changing the transcript, and can
resume from the state associated with a saved prefix. Let $\theta$
bound the probability of acceptance with $\bot$ on a single run.
Let $\varepsilon$ denote the probability of acceptance with a verified
exact output witness. The extractor seeks an \emph{exact} opening of
the old accumulator and a \emph{relaxed} opening of each fresh CCS
instance. For the latter, a short pair opens a unit multiple of the
commitment and the normalized witness satisfies the CCS relation.
The norm bound applies before division by the unit.

\paragraph{Two points of rewinding.}
We adapt the two-stage extraction argument of
Sonata~\cite[Sec.~5.3]{sonata}. Here the extractor must also recover
the projections bound in $E_D$ and respect a retry budget for each column.
First rewind to just after $E_D$ and change one challenge $c_i$,
keeping all the others fixed. Two accepting continuations with
verified openings give, up to a binding failure,
\[
          D'-D''=(c_i-c_i')D_i .
\]
The same subtraction on the witness gives a short opening scaled by
the unit $c_i-c_i'$. Dividing recovers a candidate column. There is
a subtlety here. This candidate was extracted after the sum-check
coins were known, so one cannot yet apply sum-check soundness to it.

For the analysis, rewind further to the commitments to the source
columns. Two independent continuations either give different
normalized columns, yielding a short Module-SIS relation by cross
multiplication, or agree. In the latter event the first candidate
can serve as the fixed input to the checks on the second path. One
bounds the probability of agreement \emph{and} acceptance on that path
without conditioning its coins on acceptance. If the conditional
probability of a bad candidate at a prefix is $p$, the probability
that both continuations are bad is $\mathbb E[p^2]\ge(\mathbb E p)^2$.
This accounts for the square root below.

\paragraph{Concrete loss.}
Let $M$ be the retry budget per column and $S$ the prediction budget
per commitment. Let $\Delta$ bound binding and Module-SIS failures
at the reduction's total running time. With $L$ columns,
Theorem~\ref{thm:rok} gives extraction probability at least
\[
 \varepsilon-\theta-L\bigl(|\C|^{-1}+(M+1)^{-1}\bigr)
          -\Delta-\sqrt{a_{\rm sc}+3/(S+1)+\Delta}.
\]
The live extractor uses at most $1+LM$ executions. The reductions
use at most $2(1+LM)+3S$ plus fixed work on the prefix.

For the chosen parameters $a_{\rm sc}=(161+s)/q^4$. As $s$ falls
from $512$ to $128$ to $64$, the numerator falls from $673$ to
$289$ to $225$. The corresponding $\log_2\beta_2$ values for the
Module-SIS bound are $40.00$, $39.81$ and $40.72$. At width $64$ the
larger norm budget increases this last bound.

At $s=64$ the scalar term alone is $15/q^2\simeq2^{-124.09}$. Raising
the extension degree to five changes it to
$15/q^{5/2}\simeq2^{-156.09}$. It leaves $(s,T)=(64,105)$ optimal
but increases the seven block counts to $(1,2,1,3,1,57,1)$, or
$591$ short rings after digit encoding and salts. The degree-five
figure is an analytical count. The terminal fixture in
Appendix~\ref{sec:checks} uses degree four.

Neither scalar estimate determines the security level of a complete
proof system. Even to make the square root at most $\delta$ one needs
$\delta^2>a_{\rm sc}+\Delta$ and
$S+1\ge3/(\delta^2-a_{\rm sc}-\Delta)$. The remaining terms and the
cost of the terminal argument must be budgeted separately.

%% file: protocol_appendix.tex
\section{Evaluation, Masking and Digit Decomposition}\label{sec:ringeval}
We give the three operations used before the verifier samples the
folding challenges. The first allows the evaluation claim to be updated under
ring multiplication. The second hides sum-check messages. The third
resets the norm of the incoming witness while preserving its
commitment.

\subsection{Evaluating a packed column}
Let $N=md$ be a power of two. We write $\log$ for $\log_2$.

\begin{definition}[Ring-module evaluation map]\label{def:phi}
For $u\in\K^{\log N}$ with multilinear Lagrange vector
$\chi_u=(f_{u,0},\dots,f_{u,m-1})\in(\K^d)^m$, viewing each block $f_{u,b}$ as a
polynomial in $\K[X]_{<d}$, and $\mathbf z\in\F_q^N$ packed as
$(z_0,\dots,z_{m-1})\in R_q^m$, define
\[
  \Phi_u(\mathbf z) \;:=\; \sum_{b=0}^{m-1} f_{u,b}(X^{-1})\,z_b(X) \pmod{X^d+1}
  \;\in\; R_\K,
\]
where $f(X^{-1}) := f_0 - \sum_{a=1}^{d-1} f_a X^{d-a}\pmod{X^d+1}$.
\end{definition}

\begin{lemma}[Properties of the ring-module evaluation map]\label{lem:phi}
For all $u\in\K^{\log N}$, $\mathbf z,\mathbf z_0,\dots,\mathbf z_{L-1}\in\F_q^N$,
$c_0,\dots,c_{L-1}\in R_q$, and $\gamma\in\K$, the following identities and bounds hold.
\begin{enumerate}[leftmargin=*,nosep]
\item \textbf{Exact $R_q$-linearity.}
$\Phi_u\!\left(\sum_{i=0}^{L-1} T_{c_i}\mathbf z_i\right)
 = \sum_{i=0}^{L-1} c_i(X)\,\Phi_u(\mathbf z_i)$ in $R_\K$.
\item \textbf{Multilinear readout.}
$\ct\big(\Phi_u(\mathbf z)\big) = \chi_u^\top\mathbf z = \widetilde{\mathbf z}(u)$.
\item \textbf{Scalar compression.} Writing
$D(X)=\sum_{a=0}^{d-1} D_a X^a = \Phi_u(\mathbf z)$ and
$D(\gamma):=\sum_{a=0}^{d-1} D_a\gamma^a\in\K$,
\[
  D(\gamma) \;=\; \mathbf w_{u,\gamma}^\top \mathbf z,
  \qquad\text{where}\qquad
  \mathbf w_{u,\gamma}^\top := \chi_u^\top\!\left(I - \sum_{a=1}^{d-1} \gamma^{d-a} S^a\right).
\]
Furthermore, for any distinct $D,D'\in R_\K$, $\Pr_{\gamma\leftarrow\K}[D(\gamma)=D'(\gamma)]\le (d-1)/|\K|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Ring linearity follows by interchanging the finite sums over blocks and challenges.
(2) In one block the constant coefficient of $f(X^{-1})z(X)$ is $\langle f,z\rangle$.
Summing over blocks gives the multilinear readout.
(3) For $1\le a<d$, $\ct(f(X^{-1})X^a z(X)) = \langle f, S^a z\rangle$, while
$\ct(X^a D(X)) = -D_{d-a}$. Hence $D_{d-a} = -\chi_u^\top S^a \mathbf z$.
Summing $D_0 + \sum_{a=1}^{d-1} D_{d-a}\gamma^{d-a}$ gives
$\mathbf w_{u,\gamma}^\top\mathbf z$. The error bound is Schwartz--Zippel~\cite{schwartz,zippel} on
degree $\le d-1$.
\end{proof}

\paragraph{Computing all coefficients of $\Phi$.}
Split $u=(v,w)$ into the bits within a block and the block index, with least significant index bit first. By tensor factorization $f_{u,b}(X)=\chi_w(b)\prod_{j<\log d}((1-v_j)+v_jX^{2^j})$. Thus
\[
 \Phi_u(z)=\prod_{j<\log d}\big((1-v_j)+v_jX^{-2^j}\big)
              \sum_{b=0}^{m-1}\chi_w(b)z_b(X)\pmod {X^d+1}.
\]
Stream the $m$ blocks once to compute the $d$ weighted coefficient sums. Each remaining factor applies one signed cyclic shift and $d$ scalar updates. This costs $O(N+d\log d)$ field operations, including the $O(m)$ construction of the high-bit Lagrange weights, and $O(m+d)$ extra field elements for the version that stores these weights. It avoids a separate convolution for each input block.

\paragraph{Projected evaluation for a subring challenge.}
Fix $s\mid d$, let $g=d/s$, and work in $S_{s,\K}=\K[Y]/(Y^s+1)$,
embedded by $Y=X^g$. Let $P_s$ keep the coefficients $0,g,\ldots,(s-1)g$
in that order and put $\Psi_u=P_s\Phi_u$. Writing the ambient ring as
$\bigoplus_{j=0}^{g-1}X^j S_{s,\K}$ identifies $P_s$ with projection
to the first summand. Thus for $c\in S_s$,
$\Psi_u(T_cz)=c\Psi_u(z)$ and $\ct(\Psi_u(z))=\widetilde z(u)$.
A difference unit of $S_s$ has the same inverse under the embedding, so the
identity also holds for the normalized witness in extraction. Writing
$D(Y)=\Psi_u(z)$ gives $D(\gamma)=w^{(s)\top}_{u,\gamma}z$ with
\[
 w^{(s)\top}_{u,\gamma}
 =\chi_u^\top\Big(I-\sum_{a=1}^{s-1}\gamma^{s-a}S^{ga}\Big).
\]
Distinct evaluations collide at a uniform $\gamma$ with probability at
most $(s-1)/|\K|$. A direct implementation first groups indices with
the same low $\log_2 g$ bits, weights each lane and block by the
corresponding Lagrange factors, and then applies the remaining
$\log_2 s$ binomial shifts in the small ring. At each input index
the lane and block weights multiply. The low-bit summation is the
constant-coefficient pairing within its lane. The check in Appendix~\ref{sec:checks}
compares this implementation with direct convolution.

\subsection{Masking a sum-check with a committed polynomial}
We use the sum of univariate masks from Libra~\cite[Sec.~4.1]{libra}.
In our protocol the claimed mask sum and the final evaluation must
both open against the same coefficient commitment.
For $\mu\ge 1$ and per-variable degree bound $D'\ge 1$ in odd characteristic,
sample the sparse masking polynomial
\[
  g(X)=a_0+\sum_{j=1}^{\mu}\sum_{h=1}^{D'} a_{j,h} X_j^h,
  \qquad a=(a_0,(a_{j,h})_{j,h})\leftarrow \K^{1+\mu D'}.
\]
Define $u_{\mathrm{mask}}=(2^\mu,2^{\mu-1},\dots,2^{\mu-1})$ and
$p_{\mathrm{mask}}(r)=(1,(r_j^h)_{j,h})$. These give
\[
\sum_{b\in\{0,1\}^\mu} g(b)=u_{\mathrm{mask}}^\top a,\qquad
g(r)=p_{\mathrm{mask}}(r)^\top a.
\]

\begin{lemma}[Masked sum-check with a committed mask]\label{lem:mask}
Fix a polynomial $Q$ of individual degree at most $D'$ and a target $T\in\K$
before $\zeta\leftarrow\K^\times$ and sum-check coins $r\in\K^\mu$ are sampled,
with $a$ committed before $\zeta$. Suppose a terminal check enforces
$S=u_{\mathrm{mask}}^\top a + \zeta T$ and
$H=p_{\mathrm{mask}}(r)^\top a + \zeta Q(r)$. Then the following hold.
\begin{enumerate}[leftmargin=*,nosep]
\item If $\sum_{b\in\{0,1\}^\mu} Q(b)\neq T$, the verifier accepts with
probability at most $\mu D'/|\K|$.
\item If $\sum_{b\in\{0,1\}^\mu} Q(b)=T$, then for any fixed honest verifier
coins $(\zeta,r)$, the transcript $(S, s_1,\dots,s_\mu)$ for a fresh uniform mask is uniformly
distributed over the affine subspace of sum-check-consistent transcripts,
independently of $Q$ and $T$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $\zeta\neq 0$, $\sum_b Q(b)\neq T$ implies $\sum_b(g+\zeta Q)(b)\neq S$.
At the first round where the claimed sum is false, the univariate round
polynomial differs from the true partial sum and agrees at a uniform $r_j\in\K$
with probability at most $D'/|\K|$. A union bound gives $\mu D'/|\K|$. For
hiding, in round $j$ the positive-power coefficients of $g$'s partial sum are
$2^{\mu-j}a_{j,h}$, while $a_0$ shifts $S$ by $2^\mu a_0$. Since $2\in\K^\times$,
the affine map from $a$ to $(S,\text{positive-power round coefficients})$ is
bijective. Each round's constant term is uniquely determined by its endpoint
sum.
\end{proof}
The verifier checks the equation for $S$ against the committed mask.
If the prover could supply an independent alleged mask sum, changing
that sum by $\zeta\Delta$ would cancel a target error of $-\Delta$.

\subsection{Decomposing the incoming opening}
To reset witness and randomness norms in zero knowledge while preserving both
the public Ajtai commitment $C_0=\Com(\mathbf z_0;\mathbf r_0)$ and the hidden
ring-module evaluation $D_0^{\mathrm{old}}=\Psi_{u_0}(\mathbf z_0)$, fix an
odd integer radix $B\in[3,q-1]$ and digit count $k_z\ge 2$ such that
$2\max(\|\mathbf z_0\|_\infty,\|\mathbf r_0\|_\infty)+1\le B^{k_z}$. Write
$\mathbf z_0=\sum_{j=0}^{k_z-1} B^j\mathbf z_0^{(j)}$ and
$\mathbf r_0=\sum_{j=0}^{k_z-1} B^j\mathbf r_0^{(j)}$ in balanced base-$B$
digits with $\|\mathbf z_0^{(j)}\|_\infty,\|\mathbf r_0^{(j)}\|_\infty\le \lfloor B/2\rfloor$.
Sample $k_z-1$ independent short blinding vectors
$\mathbf e^{(0)},\dots,\mathbf e^{(k_z-2)}\leftarrow\chi_s^{m_r}$ (with
$\|\mathbf e^{(j)}\|_\infty\le b_e$) and randomize the digit openings as follows.
\begin{equation}\label{eq:telescope}
  \begin{aligned}
  \tilde{\mathbf r}_0^{(0)} &:= \mathbf r_0^{(0)} + B\mathbf e^{(0)},\\
  \tilde{\mathbf r}_0^{(j)} &:= \mathbf r_0^{(j)} + B\mathbf e^{(j)} - \mathbf e^{(j-1)}
       &&(1\le j\le k_z-2),\\
  \tilde{\mathbf r}_0^{(k_z-1)} &:= \mathbf r_0^{(k_z-1)} - \mathbf e^{(k_z-2)}.
  \end{aligned}
\end{equation}

\begin{lemma}[Telescoping MLWE-randomized decomposition]\label{lem:decomp}
Let $C_0^{(j)}:=\Com(\mathbf z_0^{(j)};\tilde{\mathbf r}_0^{(j)})$ and
$D_0^{(j)}:=\Psi_{u_0}(\mathbf z_0^{(j)})\in S_{s,\K}$ for $j\in\{0,\dots,k_z-1\}$.
The following properties hold.
\begin{enumerate}[leftmargin=*,nosep]
\item \textbf{Exact linear reconstruction.}
$\sum_{j=0}^{k_z-1} B^j C_0^{(j)} = C_0$ in $R_q^\kappa$,
$\sum_{j=0}^{k_z-1} B^j D_0^{(j)} = D_0^{\mathrm{old}}$ in $S_{s,\K}$, and
$\|\tilde{\mathbf r}_0^{(j)}\|_\infty \le \lfloor B/2\rfloor + (B+1)b_e$.
\item \textbf{Computational hiding.} For $\mathbf B\leftarrow R_q^{\kappa\times(\kappa+\ell)}$,
consider an efficiently generated prefix, including
$(C_0,x_0,\mathbf z_0,\mathbf r_0)$, sampled given the public key
before the fresh masks. In the joint distribution with that prefix,
the $(k_z-1)$-tuple $(C_0^{(0)},\dots,C_0^{(k_z-2)})$ is computationally
indistinguishable from $(k_z-1)$ independent uniform elements of $R_q^\kappa$
with distinguishing advantage at most $(k_z-1)\,\varepsilon_{\MLWE}$, where
$\varepsilon_{\MLWE}$ is the $\MLWE_{R_q,\ell,\kappa,\chi_s}$ advantage.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In the weighted sum of digit randomness, mask $e^{(j)}$ occurs with coefficients $B^{j+1}$ and $-B^{j+1}$. This gives the commitment reconstruction. Linearity gives the corresponding evaluation identity. The digit norm follows from the triangle inequality.
(2) In reverse order $j=k_z-2,\dots,0$, write
$C_0^{(j)} = \mathbf A\pack(\mathbf z_0^{(j)}) + \mathbf B(\mathbf r_0^{(j)}-\mathbf e^{(j-1)}) + B(\mathbf B\mathbf e^{(j)})$
(with $\mathbf e^{(-1)}:=\mathbf 0$). Since $B\in\F_q^\times$ is invertible
modulo $q$ and $\mathbf e^{(j)}\leftarrow\chi_s^{\kappa+\ell}$ is independent of
all prior terms, dual-to-primal $\MLWE_{R_q,\ell,\kappa,\chi_s}$ implies
$(\mathbf B, B\mathbf B\mathbf e^{(j)})\approx_c (\mathbf B,\mathbf u_j)$ for
uniform $\mathbf u_j\leftarrow R_q^\kappa$. A $(k_z-1)$-step hybrid replaces
$(C_0^{(0)},\dots,C_0^{(k_z-2)})$ by independent uniform vectors in $R_q^\kappa$
(with $C_0^{(k_z-1)}$ fixed by $C_0$ and the first $k_z-1$ commitments) within
advantage $(k_z-1)\,\varepsilon_{\MLWE}$.
\end{proof}

\section{A Folding Step with a Committed Range Certificate}\label{sec:protocol}
This appendix specifies the step in Figure~\ref{fig:fold}. We distinguish
the relation carried between folds from the relation extracted for
a fresh input. We use a module commitment as in
LatticeFold+~\cite[Sec.~2.3]{lfp}, based on Ajtai's linear
map~\cite{ajtai}. For a column of $N=md$ base-field coefficients, write
$\Com(y;r)=\mathbf A\pack(y)+\mathbf B r$. A public prefix $x$ has
length $n_x<N$ divisible by $d$, so multiplication acts on complete
prefix blocks. Fix a width $s$ at both endpoints and a challenge set
$\C\subseteq S_s$ with invertible differences.

\paragraph{Accumulator relation.}
An instance is $(C,x,u,E)$ and an exact opening consists of
$(z,r,\rho)$ satisfying
\[
 \begin{aligned}
 C&=\Com(z;r), & z|_{\rm pub}&=x,\\
 E&=\Enc(\Psi_u(z);\rho),&
 \max\{\|z\|_\infty,\|r\|_\infty\}&\le b_{\rm inv}.
 \end{aligned}
\]
The prover enters with an exact opening at the incoming point $u_0$.
The terminal relation uses typed commitments $\Enc$ to field vectors.
Each type fixes a message length. Express each extension element in
the public base-field basis and each base coefficient by its canonical
base-$256$ digits. Pack each message separately and use a fresh
bounded ternary salt of $m_r$ rings. Verification checks the digits,
their recombination, and the salt against the Ajtai image. The
security analysis assumes message binding and hiding under the stated
dual Module-LWE assumption. We use the Module-SIS and Module-LWE
terminology of Langlois and Stehl\'e~\cite{langstehle}. Our bounds
retain the advantages for the specific norms and sampling distributions
as parameters.

\paragraph{Fresh inputs and extraction.}
An honest fresh instance $(C_i,x_i)$ has a CCS opening bounded by
$(b_{\rm in},b_{r,\rm in})$. The extractor returns a relaxed opening
$(\sigma,\hat z,\hat r)$, where $\sigma\in(\C-\C)\cap R_q^\times$,
\[
    \sigma C_i=\Com(\hat z;\hat r),\qquad
    \max\{\|\hat z\|_\infty,\|\hat r\|_\infty\}\le2b_{\rm inv}.
\]
The normalized witness $\sigma^{-1}\hat z$ must have prefix $x_i$
and satisfy the fresh CCS relation. In particular we make no shortness
claim for that normalized witness. To keep the accumulator exact, the
prover certifies its digit decomposition separately.

\subsection{Binding the source columns}
The first phase ends before the row challenges. Index the sources from $0$ to $L-1$. Take
$B=2^{b-1}+1$, $H=(B-1)/2$ and form $k_z$ old digit columns by
Lemma~\ref{lem:decomp}. Write $C_j^{\rm dig}$ for their
commitments, reserving $C_0$ for the incoming accumulator.
The verifier derives the last digit commitment from $C_0$ and the
others. The prover binds $D_j^{\rm old}=\Psi_{u_0}(z_j)$ together
in $E_{\rm dec}$. Append $B_f$ fresh columns and $A_c=k_z b+s_r$
auxiliary columns, each auxiliary column with an independent ternary
salt. We denote the resulting $L=k_z+B_f+A_c$ sources in this order
by $y_i$ and their commitments and prefixes by
$C_i^{\rm col},x_i^{\rm col}$.

The first $k_zb$ auxiliary columns store bit planes $Z_{jh}$ of the
shifted witness digits. Their public prefixes are fixed by the public
digits shifted by $H$. The remaining
\[
                 s_r=\left\lceil
                 \frac{(k_zb+2(k_z-1))m_rd}{N-n_x}
                       \right\rceil
\]
columns have zero public prefix. Their private suffixes store $m_rd$
bits per slice, ordered as randomness planes $R_{jh}$ followed by
mask planes $U_j^+,U_j^-$ for $j<k_z-1$. Pad unused cells with zero.

\paragraph{Rows of the range certificate.}
For $V=Z_j,R_j$ impose the following equations coordinatewise.
\[
  \operatorname{val}(V)=\sum_{h=0}^{b-1}2^hV_h-H,\qquad
  V_h(V_h-1)=0,\qquad V_{b-1}\sum_{h<b-1}2^hV_h=0 .
\]
The top-bit equation admits the endpoint $2^{b-1}$ in the shifted
representation and excludes larger values. Require
$z_j=\operatorname{val}(Z_j)$ and set $r_j=\operatorname{val}(R_j)$.
Require $U_j^\pm$ to be Boolean with $U_j^+U_j^-=0$. Write
$e_j=U_j^+-U_j^-$, $e_{-1}=e_{k_z-1}=0$, and $t_j=r_j+Be_j-e_{j-1}$.
The verifier includes all $\kappa d$ coefficient equations of
\begin{equation}\label{eq:openlink}
       F_j=\mathbf A\pack(z_j)+\mathbf B\pack(t_j)-C_j^{\rm dig}=0 .
\end{equation}
Thus the same randomness digits enter the range checks and the
opening equations.

\begin{lemma}[Exact opening certified by the rows]\label{lem:certificate}
If these rows vanish and the old digit columns have their prescribed
prefixes, $\sum_jB^jz_j$ and $\sum_jB^jr_j$ open the incoming $C_0$
with norms at most $b_{\rm inv}=(B^{k_z}-1)/2<q/2$.
\end{lemma}
\begin{proof}
Booleanity and the top-bit guard give digits in $[-H,H]$. Sum
\eqref{eq:openlink} with weights $B^j$. The $e_j$ cancel, giving the
opening with precisely the randomness on the certified tape. Each
recombined coefficient has magnitude at most $H\sum_j B^j=b_{\rm inv}$.
\end{proof}

\subsection{Reduction via two masked sum-checks}
Pad the row domain to $2^\mu\ge\max(N,m_rd,\kappa d,n_{\rm row})$,
where $n_{\rm row}$ counts fresh CCS rows. Include active-row selectors
for constants. Each residual $G_g$ uses affine slots
$v_a(X)=b_a(X)+\sum_i\widetilde{M_{ai}y_i}(X)$ with public offsets
$b_a$ and $\ell_{ai}(x)=\chi_x^\top M_{ai}$. Each fresh input contributes
its own CCS residual, and each digit-opening equation contributes one
affine slot. The same bit-plane slots feed the Booleanity, guard and
reconstruction checks. Here tildes denote Boolean
multilinear extension. The function $\eq(\tau,X)$ is the multilinear equality polynomial.

\paragraph{First sum-check.} Sample $\tau$ and independent row weights $\beta_g$.
Commit the mask $g_1$ of Lemma~\ref{lem:mask} in $C_{g_1}$, send its
Boolean sum $S_1$, and sample $\zeta_1\in\K^\times$. Check the masked
sum of $\eq(\tau,X)\sum_g\beta_gG_g(X,v(X))$ with target zero.
Check degrees and endpoint sums in each round. At the endpoint $r_x$,
bind $v=v(r_x)$ in $E_v$. The padded quadratic configuration has
individual degree $D_1=4$.

\paragraph{Second sum-check.} Sample independent $\gamma,\eta_j^0,\eta_a$.
Using the width-$s$ weights from Appendix~\ref{sec:ringeval}, form
\[
\begin{aligned}
 T_2&=\sum_{j<k_z}\eta_j^0D_j^{\rm old}(\gamma)+\sum_a\eta_a(v_a-b_a(r_x)),\\
 w_i^\top&=\mathbf1_{0\le i<k_z}\eta_i^0 w^{(s)\top}_{u_0,\gamma}
                   +\sum_a\eta_a\ell_{ai}(r_x).
\end{aligned}
\]
Commit the independent mask $g_2$ in $C_{g_2}$, sample
$\zeta_2\in\K^\times$, and send $S_2=\sum_{\rm cube}g_2+\zeta_2 T_2$.
Run $n=\log_2 N$ rounds of masked sum-check on $\sum_i\widetilde w_i(Y)\widetilde y_i(Y)$,
of individual degree two. At its endpoint $r_y$ the prover binds all
$D_i=\Psi_{r_y}(y_i)$ in $E_D$.

\paragraph{Fold and terminal check.} Draw independent uniform $c_i\in\C$. Fold the
commitments and prefixes publicly, the witness and randomness with
the same ring challenges, and bind $D'=\sum_i c_iD_i$ in $E'$.
The output is $(C',x',r_y,E')$. For the final sum-check claims $H_1,H_2$
the terminal relation verifies the seven typed openings (including
the incoming $E_0$) and all six equations
\begin{align}
 D^{\rm prev}&=\textstyle\sum_jB^jD_j^{\rm old},&
 S_1&=\textstyle\sum_{\rm cube}g_1,\label{eq:terminalA}\\
 H_1&=g_1(r_x)+\zeta_1\eq(\tau,r_x)\textstyle\sum_g\beta_gG_g(r_x,v),&
 S_2&=\textstyle\sum_{\rm cube}g_2+\zeta_2T_2,\nonumber\\
 H_2&=g_2(r_y)+\zeta_2\textstyle\sum_i\widetilde w_i(r_y)\ct(D_i),&
 D'&=\textstyle\sum_ic_iD_i.\nonumber
\end{align}
Here $D^{\rm prev}$ is the message in $E_0$. The weights are public,
including the matrix rows in \eqref{eq:openlink}.
The witness opens $E_0$, $E_{\rm dec}$, $C_{g_1}$, $E_v$,
$C_{g_2}$, $E_D$ and $E'$. It contains no source column openings. At the end of the chain a decider checks the
exact accumulator relation, including the output norm bounds.

\section{Security of the Folding Step}\label{sec:security}
We analyze the interactive step of Appendix~\ref{sec:protocol}.
Completeness uses the norm certificate. Privacy concerns the view of
an honest verifier. The extraction statement is for a classical
resettable prover and assumes the terminal observer defined below.
The bounds on the dimensions of evaluation states in
Sections~\ref{sec:hints}--\ref{sec:akita} use none of these assumptions.

\subsection{Completeness and honest-verifier privacy}
\paragraph{Completeness.}
For old digits, fresh inputs and auxiliary columns the respective
witness bounds are $(H,b_{\rm in},1)$ and the randomness bounds are
$(H+B+1,b_{r,\rm in},1)$. By the coefficient norm bound,
\[
 \begin{aligned}
 b_z^*&=T(k_z H+B_f b_{\rm in}+A_c),\\
 b_r^*&=T(k_z(H+B+1)+B_f b_{r,\rm in}+A_c).
 \end{aligned}
\]
If both bounds are at most $b_{\rm inv}<q/2$, the honest folded
opening meets the input relation of the next step. The public prefix
is preserved because it ends on a block boundary. Correctness of the
folded evaluation follows from $S_s$-linearity of $\Psi_{r_y}$.
Across a sequence of honest steps only the completeness errors of
the terminal arguments accumulate.

\paragraph{Simulation assumptions.}
Assume the terminal argument has auxiliary-input special
honest-verifier zero knowledge with error $\eta_{\rm term}$.
Its simulator must be a total efficient algorithm, since later
hybrids run it on modified statements. The indistinguishability
guarantee is used only on true statements. Assume the fresh
commitments have the hiding distributions used in
Lemma~\ref{lem:decomp}, with advantage at most
$\varepsilon_{\rm MLWE}$ per replacement, in the presence of the
efficiently generated auxiliary information available at that point.

\paragraph{Hybrid argument.}
Fix the public incoming instance and the fresh public inputs.
The following changes take the verifier's view from an honest
execution to a distribution sampled without the openings.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item Simulate the terminal argument on the honest statement with
the prescribed verifier coins. This costs $\eta_{\rm term}$.
For subsequent hybrids run this same algorithm on the statement
determined by the current transcript.
\item Replace the six new typed commitments
$E_{\rm dec},C_{g_1},E_v,C_{g_2},E_D,E'$ by commitments to zeros
of the corresponding lengths. The incoming $E_0$ remains fixed.
Generate the public sum-check messages as before. With the mask
commitments replaced, Lemma~\ref{lem:mask} allows sampling each
masked transcript directly from its consistency space. Condition
on the preceding transcript and honest coins for each segment.
The second mask is independent of the first.
\item Replace the auxiliary commitments by independent uniform
images. During these replacements one can still sample all digit
masks and the associated bit planes. Recompute the public fold
from the current commitments and challenges.
\item Replace the first $k_z-1$ digit commitments in reverse order
using Lemma~\ref{lem:decomp}. At each replacement the successor
using the same mask has already been replaced. Derive the final
digit commitment from the public reconstruction equation.
\end{enumerate}
The resulting distribution requires only public inputs and fresh
coins. The per-step distinguishing advantage is at most
$\eta_{\rm term}+(6+A_c+k_z-1)\varepsilon_{\rm MLWE}$. For a fixed
sequence of honest transitions under the same auxiliary-input
assumptions, replace the steps from last to first and sum the losses.

\subsection{Bounded extraction}
\paragraph{Terminal observer.}
An observer sees an execution and returns verified openings of the
seven typed commitments or $\bot$. It preserves the prover's messages
and verifier coins. The probability of acceptance with observation
$\bot$ in one execution is at most $\theta$. Whenever the extractor
restores a prover prefix it can also restore the observer state for
that prefix and run a bounded number of continuations. All binding
advantages are evaluated at the total cost of these experiments.
This interface is an additional requirement on a terminal argument.
A knowledge extractor with an unspecified rewinding schedule would
not by itself justify this use of the observer.

Call an execution \emph{eligible} if it accepts, supplies a verified
exact output witness, and the observer supplies the terminal
openings. The next two bounds are on joint events with eligibility.
Neither lemma assumes that verifier coins stay uniform after
conditioning on acceptance.

\begin{lemma}[A bounded coordinate fork]\label{lem:fork}
Fix the state just before $\mathbf c\in\mathcal C^L$. On a fresh live execution, fix all coordinates except $i$ and run at most $M$
independent trials with fresh choices of $c_i$ and terminal coins. The
probability that the live execution is eligible yet yields no eligible
distinct fork is at most $1/|\mathcal C|+1/(M+1)$.
\end{lemma}
\begin{proof}
On a fixed coordinate line, let $p$ be its eligible mass (including
suffix coins). Excluding the live challenge removes at most
$1/|\mathcal C|$, so setting $u=(p-1/|\mathcal C|)_+$ bounds the joint
failure mass by
$p(1-u)^M\le 1/|\mathcal C|+u(1-u)^M\le 1/|\mathcal C|+1/(M+1)$.
Averaging over the line establishes the bound under a deterministic
retry limit while accommodating isolated accepting points.
\end{proof}

\begin{lemma}[Predicting a committed message]\label{lem:predict}
At a send boundary, simulate at most $S$ independent continuations of
the saved state, stopping at the first eligible one to predict the
relevant commitment's opened message (or outputting a fixed default),
and then resume the live execution with independent coins. Outside an
exhibited binding collision, the probability of a live eligible
execution with an incorrect prediction is at most $1/(S+1)$.
\end{lemma}
\begin{proof}
Condition on the prefix and let $p$ be its eligible mass. Whenever both
a trial and the live path are eligible, distinct verified messages yield
a binding collision. The remaining joint failure mass is
$p(1-p)^S\le 1/(S+1)$. Since predictions are sampled prior to the
subsequent live challenges, the bound holds for prefixes generated by
the live transcript.
\end{proof}

\begin{theorem}[Bounded extraction for the folding step]\label{thm:rok}
Assume the terminal observer above and a classical resettable prover. Let $\varepsilon$ be the probability of acceptance with a verified exact
output witness, and let $M,S\ge 1$ be integer budgets. Write
$n=\log_2 N$,
\[
 a_{\rm sc}=(\mu D_1+\mu+1+2n+s)/|\K|,\qquad
 \beta_2=8Tb_{\rm inv}\sqrt{(m+m_r)d},
\]
and let $\Delta$ upper bound the total probability of an exhibited
evaluation-message binding collision or a nonzero outer MSIS vector of
norm at most $\beta_2$ in the reduction experiments below (a sum of the
corresponding advantages at their actual runtimes suffices). Then a
bounded extractor returns an exact opening of the incoming accumulator
and one relaxed CCS opening for each fresh instance with probability at
least
\[
 \varepsilon-\theta-L\big(|\mathcal C|^{-1}+(M+1)^{-1}\big)-\Delta
 -\sqrt{a_{\rm sc}+3/(S+1)+\Delta}.
\]
The live extractor performs at most $1+LM$ full or partial executions,
while the reductions bounding its error perform at most $2(1+LM)+3S$
executions plus fixed prefix work.
\end{theorem}
\begin{proof}
\emph{Extracting candidate columns.}
Freeze the prover's random tape, the common parameters, and (in an
oracle instantiation) the random function, averaging over their
distribution at the end. From a single eligible live execution, fork
each coordinate $i$ using Lemma~\ref{lem:fork} and verify the output
witness and terminal openings on every used fork. Unless a binding
collision occurs, the output's $D'$ matches the message opened for $E'$
and the pre-fold $E_D$ opens to the same tuple across all forks.
Subtracting the two output commitment, prefix, and evaluation equations
at coordinate $i$ gives
\[
 \sigma_i C_i^{\rm col}=\Com(\hat y_i;\hat r_i),\quad
 \hat y_i|_{\rm pub}=T_{\sigma_i}x_i^{\rm col},\quad
 \Psi_{r_y}(\hat y_i)=\sigma_i D_i,
\]
where $\sigma_i=c_i-c_i'$ is a unit and both difference norms are at
most $2b_{\rm inv}$. Defining the candidate $Y=(\sigma_i^{-1}\hat y_i)_i$,
we have $D_i=\Psi_{r_y}(Y_i)$ for every $i$. Retain the live
$E_0,E_{\rm dec}$ openings with $Y$ and check the row residuals and old
evaluation directly. Whenever these checks pass, Lemma~\ref{lem:certificate}
yields the exact incoming opening (with its $E_0$ salt from the live
terminal observer), and the fresh coordinates yield the claimed relaxed
CCS openings.

\emph{Fixing the columns before the sum-checks.}
Let $b$ denote the probability that all forks succeed while the
resulting candidate fails the direct checks (excluding exhibited
collisions). Run two independent labelled experiments after the same
source-commitment prefix, including the prover tape. Conditional independence and
Jensen's inequality imply that both experiments are bad simultaneously
with probability at least $b^2$. We compare openings one column at a
time. Wang and Fu~\cite{compare} analyze the general cost of clearing
challenge denominators in such comparisons. Here each opening has
a single denominator. If the normalized witness columns
differ at some coordinate $i$, cross-multiplying the two relaxed
openings yields a nonzero MSIS vector (as both factors are units) of
coefficient norm at most $8Tb_{\rm inv}$ (since $\|\sigma_i\|_1\le 2T$),
and hence $\ell_2$ norm at most $\beta_2$. Otherwise the columns agree:
fix the first candidate together with its $E_0,E_{\rm dec}$ messages,
independently generate the second \emph{unconditioned} live path, and
apply Lemma~\ref{lem:predict} at $C_{g_1},E_v,C_{g_2}$ to fix both mask
polynomials and the affine-slot claims at their send boundaries (the
live $E_0,E_{\rm dec}$ messages agree with the first candidate's
openings by binding).

\emph{Bounding acceptance on the second path.}
Use the first candidate as fixed columns for the second path. On
agreement its endpoint values are exactly those enforced by the
column forks. If the direct checks fail, at least one of the
following events must occur, apart from a failed prediction or an
exhibited collision.
\begin{itemize}[leftmargin=*,nosep]
\item A wrong old digit evaluation survives compression at $\gamma$.
A nonzero polynomial of degree at most $s-1$ vanishes with
probability at most $(s-1)/|\K|$.
\item A nonzero vector of evaluation or slot errors vanishes under
the independent $\eta$ weights, or a false target survives the second
sum-check. These events cost at most $1/|\K|$ and $2n/|\K|$.
\item Given correct slots, an invalid Boolean row table survives
the $\beta$ batching and evaluation at $\tau$, or a false row target
survives the first sum-check. Fix a nonzero row. The batching kills
that row with probability at most $1/|\K|$. Otherwise the multilinear
extension of the batched table is nonzero, so evaluation costs at most
$\mu/|\K|$. The first sum-check adds $\mu D_1/|\K|$.
\end{itemize}
If none occurs, the first terminal equation also recovers the correct
incoming evaluation. Summing gives $a_{\rm sc}$. These bounds concern
intersections with agreement and acceptance on a fresh second path.
The three predictions add at most $3/(S+1)$ by Lemma~\ref{lem:predict}.
It follows that $b^2\le a_{\rm sc}+3/(S+1)+\Delta$.
On the live path, subtract $\theta$, the $L$ losses from
Lemma~\ref{lem:fork}, the collision allowance $\Delta$, and $b$ from
$\varepsilon$. This gives the stated probability. One live execution
and its forks cost at most $1+LM$ executions. The two-path experiment
doubles that count and adds three prediction budgets.
\end{proof}

\paragraph{Cost of extraction.}
For inverse-polynomial $\varepsilon$, choosing
$M=O(L/\varepsilon)$ and $S=O(1/\varepsilon^2)$ with suitable constants
yields inverse-polynomial extraction probability whenever the
computational errors are negligible at those runtimes. Backward
substitution extends the guarantee to any fixed folding depth with
nested extraction costs.

\paragraph{An example of the observer interface.}
We work in the classical random-oracle model. Consider a three-party
MPC-in-the-head argument~\cite{ikos} as in ZKBoo~\cite{zkboo}. For this
example assume salted view commitments, access to the oracle query
log at commitment time, and a consistency check from which three
consistent views determine a valid witness. The observer keeps the
prefix log on reset. In the absence of guessing and collisions, either
the views supply a witness or at most two of the three challenges per
repetition pass. With $t$ independent
ternary challenges the error is $(2/3)^t$ plus oracle guessing and
collision probabilities at the total query budget.
Symphony and Sonata give related approaches to compiling and certifying
folds~\cite{symphony,sonata}. A succinct instantiation using
RoKoko- or LaBRADOR-style ring arguments would need an observer for the
six equations in \eqref{eq:terminalA}~\cite{rokoko,labrador}.

\section{Parameter Accounting for Reproducible Verification}\label{sec:params}
Take $q=2^{64}-59$, $d=512$, $e=4$, $N=2^{20}$, $n_x=512$, $\mu=24$,
$(D_1,D_2)=(4,2)$, $B_f=64$, $(\kappa,m_r)=(3,9)$ and
$(b_{\rm in},b_{r,\rm in})=(256,1)$. Each fresh input has three
affine slots and one quadratic product. The randomness tape occupies
one column for each radix in Table~\ref{tab:cost}.
\begin{table}[H]\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Changing the radix at fixed arity $64$, width $512$ and ternary challenges of norm at most $64$. $A_c$ counts auxiliary columns, $J$ counts affine slots, and $W$ counts short ring elements in the terminal witness (including seven salts). Traffic is prover to verifier before the terminal proof.}\label{tab:cost}
\begin{tabular}{rrrrrrrr}
\toprule
$B$ & $k_z$ & $A_c$ & $L$ & $J$ & $b_{\rm inv}$ & $W$ & KiB\\
\midrule
257 & 3 & 28 & 95 & 256 & 8,487,296 & 3,295 & 437.69\\
129 & 3 & 25 & 92 & 250 & 1,073,344 & 3,199 & 401.69\\
2,049 & 2 & 25 & 91 & 246 & 2,099,200 & 3,135 & 389.69\\
\bottomrule
\end{tabular}
\end{table}
The prefix has $(k_z-1)+A_c+6$ new commitments of $12$ KiB each and
182 extension scalars for both sum-checks. At radix 2049 this gives
$L=91$, $J=246$ and $b_{\rm inv}=2{,}099{,}200$. The witness and
randomness norm bounds specialize to $18{,}457T$ and $6{,}237T$.
Table~\ref{tab:width-account} uses the same radix and seven-message
layout across widths. Table~\ref{tab:application} gives the ring count.
\begin{table}[H]\centering
\setlength{\tabcolsep}{4pt}
\caption{Width comparison at radix 2049 and $e=4$. The coefficient
count precedes digit decomposition. Short rings include all seven salts.}
\label{tab:width-account}
\begin{tabular}{rrrrrr}\toprule
$s$ & $T$ & $b_z^*$ & $b_r^*$ & Base coefficients & Short rings\\\midrule
512 & 64 & 1,181,248 & 399,168 & 196,096 & 3,135\\
128 & 56 & 1,033,592 & 349,272 & 50,176 & 855\\
64 & 105 & 1,937,985 & 654,885 & 25,856 & 487\\\bottomrule
\end{tabular}
\end{table}

\subsection{Verification of the two-factor threshold}\label{sec:harness}
In Lean~4 we write $m=k/2$. The theorem
\texttt{exact\_two\_factor} proves that $B_2(2m,T)$ is the greatest
attainable cardinality for a family escaping the canonical subring.
The declaration \texttt{closed\_above\_lee} gives closure above $L(m,T)$,
and \texttt{above\_threshold} gives the full canonical product span
above $B_2(2m,T)$. The equivalence \texttt{maximizer\_iff} characterizes
the maximizers in both directions, including ties. The lemma
\texttt{difference\_unit} proves invertibility of differences of distinct short
vectors. The formal proof uses the pivot argument in
Theorem~\ref{thm:two} and replaces the linear Kneser inequality by
the following direct dimension argument.

\paragraph{A direct product-space argument.}
We use a variant of the linear Kemperman transform~\cite{eliahou}.
We give the dimension argument explicitly because the ambient algebra
can have zero divisors.
For spaces $A,B$ with $1\in B$, if $xB\not\subseteq A$ for some $x\in A$,
replace them by $A+xB$ and $B\cap\{b:xb\in A\}$. The map
$b\mapsto xb\bmod A$ on $B$ shows that the dimension sum is unchanged.
The first space increases, the second still contains $1$, and their
product lies in $AB$. Iteration terminates with a space $X$ satisfying
\[
 A\subseteq X\subseteq AB,\qquad
 \dim A+\dim B\le\dim X+\dim\operatorname{Stab}(X).
\]
In a field factor of power-of-two degree, for $A\ne0$ the stabilizer
is a subfield whose degree divides $\dim X$. Thus if $n$ is a power
of two and $\dim A+\dim B>n$, then $\dim AB\ge n$. Indeed, if
$0<\dim X<n$, the stabilizer degree divides both $\dim X$ and $n$,
so their difference is at least that degree.

Suppose a field projection is injective on $V=U^2$, with $1\in U$,
$\dim U>n/2$ and $\dim V\le n$. Set $H=\operatorname{Stab}(V)$.
Apply the iteration with $A=B=HU$, whose product is $V$.
Since $1\in X$, its stabilizer lies in $X$ and embeds into the field
under the same projection. The divisibility argument gives $X=V$
of dimension $n$. The resulting inequality $2\dim(HU)\le n+\dim H$
and the fact that $\dim H$ divides $\dim(HU)$ force $\dim H=n$ as
in the main proof. Hence $V$ is an algebra.

\paragraph{Handling a projection with a kernel.}
Order the factor projections $p,t$ so that $\dim p(U)\le\dim t(U)$.
Take $\dim U>m$ and $\dim p(U)>m/2$. If $p$ is injective on $U$,
the field bound gives $\dim p(V)\ge 2m$, so $p$ is injective on $V$
and the preceding argument applies with $n=2m$. Otherwise put
$A=t(U\cap\ker p)$ and $B=t(U)$. Then $A\ne0$ and
$\dim A+\dim B\ge\dim U>m$. Thus $\dim(V\cap\ker p)\ge m$ since
$t(V\cap\ker p)$ contains $AB$. Also $\dim p(V)\ge m$, giving
equality in both bounds. Applying the field case at $n=m$ shows that
$p(V)$ is a field of degree $m$. Consequently $p(c^{q^m})=p(c)$ for
each challenge. The power map permutes short vectors by signed
coefficient permutations. Injectivity on these vectors implies
$c^{q^m}=c$, placing $c$ in $S_k$. Indeed, the fixed algebra in the two
field factors has dimension $2m$ and contains $S_k$. This proves
$V=S_k$.

\paragraph{Formalization boundary.}
The formal statement is a reduction from explicit algebraic and
counting inputs. These comprise the cyclotomic CRT and Frobenius data,
the geometry and cardinalities of the Lee-ball sections, the
power-basis data for the first $m$ monomials, and the signed-inversion
classification and counts from Theorem~\ref{thm:sharp}. The Lean project
does not construct all these inputs from the quotient ring. It verifies
the short-pair injectivity argument, the product-rank interpretation
of $|A+A|$, and the integer comparisons for both Akita schedules and
both worked examples. See \texttt{formalization/README.md} for the
precise hypotheses and build commands.

\clearpage
\subsection{Reproducible numerical checks}\label{sec:checks}
Run the six scripts with Python~3.9 or later and assertions enabled.
\begin{itemize}[nosep,leftmargin=*]
\item \texttt{check\_algebra.py} checks the prime, challenge counts, digit
bounds, masked sums and finite-budget inequalities.
\item \texttt{akita\_checks.py} checks both root schedules from
Section~\ref{sec:akita}, including their two-factor and half-width
thresholds, the identity in each span, and the one- and two-draw ranks.
Passing \texttt{--upstream DIR}
additionally verifies the pinned input files and root catalog rows.
\item \texttt{subring\_checks.py} checks the extremizers and the worked widths.
For $(q,d)=(17,4)$ it enumerates exactly 94 exceptional multilinear points
among all 289.
\item \texttt{check\_two\_factor.py} enumerates the spans of short vectors for
$(q,d,k)=(101,8,4)$, requiring $1$ in the span. A prefix with product rank above
four is discarded. For a three-dimensional prefix with product rank
four, the only possible admissible four-dimensional extension is its
product span. The script saturates each
candidate with its short elements and records all maximizing spans.
\item \texttt{readout\_kernel.py} compares full and projected evaluations
with direct convolution.
\item \texttt{target\_terminal.py --width 64} (also \texttt{128}) checks
all seven typed openings and six terminal equations at $e=4$ on synthesized
endpoint claims, including rejection of altered inputs.
\end{itemize}

\paragraph{Checking the equality cases.}
For $(q,d,k)=(101,8,4)$ the four admissible coordinate supports are
$\{0,j\}$ with $j\in\{1,3,5,7\}$. The two other candidates are the
signed-inversion fixed algebras. The exhaustive counts below test both
strict inequalities and the tie in~\eqref{eq:two-threshold}. In the tie
all six spans attain the same maximum.
\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
& & & & \multicolumn{2}{c}{Maximizing spans}\\
\cmidrule(lr){5-6}
$T$ & $L(2,T)$ & $W(4,T)$ & Maximum & Coordinate & Signed inversion\\\midrule
2 & 13 & 11 & 13 & 4 & 0\\
3 & 25 & 25 & 25 & 4 & 2\\
4 & 41 & 57 & 57 & 0 & 2\\\bottomrule
\end{tabular}
\end{center}